\documentclass[a4paper,11pt]{article}
\usepackage{xcolor,etoolbox}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{needspace}
\usepackage{enumitem}
\usepackage[hidelinks,pdfusetitle,linktoc=page]{hyperref}
\setlist[enumerate]{topsep=4pt,itemsep=2pt,parsep=0pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\numberwithin{equation}{section}

\newcommand{\E}{\mathbb E}
\newcommand{\ee}{\mathrm e}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\bv}{\mathbf v}
\newcommand{\bxi}{\boldsymbol\xi}
\newcommand{\bPi}{\boldsymbol\Pi}
\newcommand{\bPsi}{\boldsymbol\Psi}
\newcommand{\f}{\mathsf f}
\newcommand{\F}{\mathsf F}
\newcommand{\dec}{\mathsf{dec}}
\newcommand{\DISJ}{\mathsf{DISJ}}
\newcommand{\Qow}{\mathsf Q^{\to}_{1/3}}
\newcommand{\Rint}{\mathsf R_{1/3}}
\newcommand{\leg}{\mathrm{leg}}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\KL}{\mathrm D}
\newcommand{\Ent}{\mathrm H}

\makeatletter
\patchcmd{\@maketitle}{\null\vskip 2em}{}{}{}
\patchcmd{\l@section}{\addvspace{1.0em \@plus\p@}}{\addvspace{3pt}}{}{}
\makeatother

\title{Exponential Separation of One-Way Quantum and Interactive Classical Communication for Total Functions}
\author{%
  Haoyu Wang\\
  \normalsize Penn State University\\
  \normalsize\texttt{hjw5492@psu.edu}
  \and
  Pei Wu\\
  \normalsize Penn State University\\
  \normalsize\texttt{pei.wu@psu.edu}%
}
\hypersetup{pdfauthor={Haoyu Wang and Pei Wu}}
\date{}

\begin{document}
\maketitle
\vspace{-2em}

\begin{abstract}
For an arbitrarily small constant  $0<\varepsilon<1/2$, we construct a 
total Boolean function $\mathsf{F}_{n}$ on two $n$-bit inputs. Without prior entanglement, the one-way quantum communication complexity of $\mathsf{F}_{n}$  is
$\Theta_\varepsilon(\log n)$, and the public-coin randomized communication
complexity with unrestricted interaction is $\Theta_\varepsilon(n^{1/2-\varepsilon})$.

Our construction takes the OR of many individually easy tests that Bob
can perform using the same quantum message. To keep Bob's input short,
we encode these tests as a walk on a constant-degree expander. We then
exploit concentration along the walk to prove a classical communication
lower bound linear in the number of tests.
\footnote{   \textbf{Note on this version.}
    We developed this work through repeated discussions with
    \mbox{GPT-5.6 Pro} and \mbox{GPT-6 Pro}, with extensive human
    steering throughout.
    We obtained our main result around November~20,~2026. Since then, we
    have been working to understand the proof in depth and to explain it clearly.

    However, in light of the release of a concurrent work by Abhishek Anand
    (Hexagon~\href{https://hexagonmath.org/2612.00289v1}{\underline{\texttt{2612.00289v1}}},
    posted December~3,~2026) and the release of \mbox{GPT-6.3 Astra},
    we have decided to share this preliminary version now. This version
    is only mathematically complete, and we take responsibility for its correctness.

    We prepared this draft with assistance from \mbox{GPT-6.3 Astra},
    \mbox{GPT-6.2 Sol}, and \mbox{GPT-6.1 Terra}. 
    We plan to release a revised version soon with a detailed AI disclosure.}
\end{abstract}

\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}

How much classical communication is needed to compute a Boolean
function that has a short one-way quantum protocol? In Yao's model
of communication complexity~\cite{yao79,yao93}, Alice receives $x$, Bob
receives $y$, and their goal is to compute $\F(x,y)$. In a one-way quantum
protocol, Alice sends a state without knowing $y$. Bob uses $y$ to
choose how to measure it. With classical interaction, Bob can tell
Alice what he needs to know about $x$ before she sends a single bit.

Even with this freedom, classical protocols can require exponentially
more communication. Consider the Vector-in-Subspace problem studied by Klartag
and Regev~\cite{kr}. For even $d$, Alice holds a unit vector
$\mathbf u\in\mathbb R^d$ and Bob holds a subspace $H$ of dimension
$d/2$. They are promised that $\mathbf u$ lies in $H$ or in its
orthogonal complement $H^\perp$. Alice sends $\mathbf u$ as a state
on $\lceil\log_2 d\rceil$ qubits. Bob measures with respect to $H$
and $H^\perp$ and learns with certainty which subspace contains
$\mathbf u$. Klartag and Regev proved that every measurable randomized
protocol with error at most $1/3$ requires $\Omega(d^{1/3})$ bits,
regardless of the number of rounds. Chengu Wang~\cite{wangVSP} raised this
lower bound to $\Omega(\sqrt d)$, matching Raz's upper bound~\cite{raz}.

Without the promise, the projections of $\mathbf u$ onto $H$ and
$H^\perp$ can have equal length. In that case, whichever answer we
assign to the input, Bob's measurement has error $1/2$. Can an
exponential advantage persist for a \emph{total Boolean function}, where every
input pair has a prescribed answer?

Klauck~\cite{klauck} asked whether a total function could have an
efficient one-way quantum protocol but no efficient one-way randomized
protocol. Aaronson~\cite[Section~6]{aaronson}
asked whether the two complexities are always polynomially related.
We show that the gap can be exponential even when the classical protocol
may use arbitrarily many rounds.

Let $\F:\mathcal X\times\mathcal Y\to\{0,1\}$ be a total Boolean function
on finite sets. For $0<\delta<1/2$, we measure worst-case communication
and require Bob to output $\F(x,y)$ with error at most $\delta$ on
every input pair. All protocols may use public randomness independent
of the inputs. Write $\mathsf Q^\to_\delta(\F)$ for the minimum number
of qubits in one message from Alice to Bob without prior entanglement.
Write $\mathsf R_\delta(\F)$ for the minimum number of classical bits
exchanged with no round limit and $\mathsf R^\to_\delta(\F)$ for the
corresponding cost with one message from Alice to Bob. For fixed coins,
a classical protocol is a binary tree. Each internal node specifies who
sends the next bit, and Bob's output depends on the leaf and $y$.

For integers $t\ge0$, write $[t]=\{1,\ldots,t\}$. We use $\log$ for
base-$2$ logarithms and $\ln$ for natural logarithms. A family
$(\F_n)_{n\ge1}$ on two $n$-bit inputs is explicit if a deterministic
algorithm evaluates $\F_n$ in $\operatorname{poly}(n)$ time.

\begin{theorem}\label{thm:main}
For an arbitrarily small positive constant $\varepsilon$, there exists an explicit family of
total Boolean functions $\F_n:\{0,1\}^n\times\{0,1\}^n\to\{0,1\}$ such that
\[
  \Qow(\F_n)=\Theta_\varepsilon(\log n),
  \qquad
  \Rint(\F_n)=\Theta_\varepsilon(n^{1/2-\varepsilon}).
\]
\end{theorem}

Section~\ref{sec:encoding} defines $\F_n$, and Appendix~\ref{sec:explicit}
proves explicitness (Lemma~\ref{lem:explicit}). The quantum upper bound
in Section~\ref{sec:upper} and the classical lower bound in
Section~\ref{sec:lower} give the exponential separation.

Alice holds two polynomials over a finite field. A single query asks
whether they satisfy a polynomial identity. Bob can check it with
$O_\varepsilon(\log n)$ classical bits. He sends Alice a random point and
its image under the linear map in his query. She returns the values of
both polynomials at both points. A root bound ensures that a false
identity passes this check with low probability.

In $\F_n$, Bob has a list of $t=\Theta_\varepsilon(n^{1/2-\varepsilon})$
queries and wants to know whether at least one passes. To fit the list
into $n$ bits, we assign a query to each vertex of an expander and
let Bob's input specify a walk. Once the starting vertex is fixed,
each additional query takes just three input bits. Illegal queries
always fail, and illegal input encodings give output $0$.

One quantum message suffices for the entire list
(Theorem~\ref{thm:quantum-upper-concrete}). Alice sends a constant
number of copies of a quantum fingerprint~\cite{fingerprint}, a uniform
superposition over points paired with the two polynomial values at each
point. Each legal query specifies a group of permutations of the
possible point--value pairs. Bob tests invariance under this group by
a projective measurement. The root bound now takes the place of
the promise in Vector-in-Subspace. On the initial message, Bob accepts
a true identity with probability at least $19/20$ and a false one with
probability at most $1/(100t)$. Gao's quantum union bound~\cite{gao}
controls the error when Bob tests the queries in order, reusing the
state after each rejection.

Even computing the OR of the answers requires $\Omega(t)$ classical
bits (Theorem~\ref{thm:classical-lower}). With a uniform walk and
independent uniform polynomials, all queries fail with high probability.
Now choose a uniform position on a uniform walk and sample the
polynomials so that the query there passes with high probability.
The key is that this query remains nearly uniform even after restricting
Alice's input to any sufficiently large set.

For fixed public coins, a short protocol partitions the inputs into
few rectangles, one per transcript. Under independent inputs, Alice's
side of the rectangle is therefore large with high probability.
The single-query estimate and concentration along the walk then bound
the total variation distance between the two joint distributions of
Bob's input and the transcript.
This distance is too small to allow the difference in acceptance
probabilities required by the error bound.

Appendix~\ref{sec:quantum-lower} derives the matching quantum lower
bound from the classical lower bound using Montanaro's
analysis~\cite[Appendix~A]{montanaro} of Raz's projection
protocol~\cite{raz}. Appendix~\ref{sec:classical-upper} gives a matching
$O(t)$-bit classical protocol by reducing the list to one instance of
sparse set disjointness.


\paragraph{Related work.}
Raz~\cite{raz} proved an exponential separation for a partial Boolean
function using two quantum messages. With both protocols restricted
to one message, Bar-Yossef, Jayram, and Kerenidis~\cite{bjk} obtained
an exponential separation for Hidden Matching, and Gavinsky et
al.~\cite{gkkrw} did so for a partial Boolean variant. Interaction makes
both problems easy. Bob sends the endpoints of one edge in his matching,
and Alice returns the parity of the two corresponding bits. In the
Boolean variant this parity suffices because Bob's edge labels either
agree with all the parities or disagree with all of them.

Gavinsky~\cite{gavRelation} separated one-way quantum from interactive
classical communication for a relation, where several outputs may be
valid. Such separations are known for total search problems with
efficiently verifiable solutions~\cite{ggjl} and, in another example,
with $b$ qubits versus $\Omega(2^b)$ bits~\cite{adgg}. Klartag and
Regev~\cite{kr} obtained an exponential separation for a partial Boolean
function.

For total Boolean functions, Buhrman, Cleve, and Wigderson~\cite{bcw}
obtained a nearly quadratic advantage for set disjointness.
Anshu et al.~\cite{anshu} used a lookup table to obtain a superquadratic
gap, and later work gave nearly cubic separations~\cite{bs,ssw}.
Gavinsky~\cite{gavTotal} used the lookup construction to obtain an
exponential separation with two messages. Alice's quantum
message lets Bob find a candidate address in a table. Bob then sends
Alice the address and the information she needs to check the entry.
Le Gall~\cite{legall} compressed the table and raised the classical
lower bound to $\sqrt n$ up to logarithmic factors, still with two
messages.

How much of this advantage is possible without a reply from Bob?
For total functions in the one-way model, Gavinsky~\cite{gavOne}
obtained a quadratic gap and Anand~\cite{anandOne} obtained $O(\log n)$ qubits versus
$\Omega(\sqrt{n/\log n})$ bits. For Anand's function, the classical cost
falls to $O(\log n)$ bits if Bob can first send a linear map telling
Alice where to evaluate one of her polynomials.

In concurrent work, Anand~\cite{anandInteractive} obtained $O(\log n)$
qubits versus $\Omega((n/\log n)^{1/4})$ bits in the same model as
Theorem~\ref{thm:main}. Both constructions ask whether at least one
identity in a list holds. Anand's lower bound uses independent queries.
We use a walk to encode a longer list in $n$ bits and prove a tight
classical bound of $\Theta_\varepsilon(n^{1/2-\varepsilon})$ bits.

\paragraph{Notations.} \label{sec:notation}For distributions $\mu,\nu$ on a finite nonempty set
$\mathcal S$, the total variation distance is $\TV(\mu,\nu)=
\tfrac12\sum_{u\in\mathcal S}|\mu(u)-\nu(u)|=
\sum_{u\in\mathcal S}(\mu(u)-\nu(u))_+$, where $r_+=\max\{r,0\}$.
Write $\upsilon_{\mathcal S}$ for the uniform distribution,
$\mathbf 1_A$ for the indicator of an event $A$, and
$\supp\mu=\{u\in\mathcal S:\mu(u)>0\}$. Inequalities between measures
are pointwise. In nats, entropy is $\Ent(\mu)=-\sum_{u\in\supp\mu}\mu(u)\ln\mu(u)$
and relative entropy is $\KL(\mu\Vert\nu)=
\sum_{u\in\supp\mu}\mu(u)\ln(\mu(u)/\nu(u))$, with value $+\infty$
if $\nu$ vanishes anywhere on $\supp\mu$.

\section{Construction of the Boolean Function}\label{sec:construction}

Alice's input encodes two polynomials, and Bob's encodes a walk that
specifies a list of queries about them. On legal inputs, $\F_n$ accepts
if at least one query passes. Section~\ref{sec:list} defines the queries
and the walk. Section~\ref{sec:encoding} gives the bit-string construction
(Definition~\ref{def:F}), and Section~\ref{sec:symmetry} establishes the
symmetry used by both protocols.

\subsection{From a Single Query to a List}\label{sec:list}

A legal query specifies a group of linear substitutions and a rule for
turning Alice's polynomials into two rational functions. The query passes
if every substitution in the group leaves both functions unchanged.

\paragraph{Field and homogeneous forms.}\label{sec:field}
Fix a positive constant $\varepsilon<1/2$ and set $a=\lceil1/\varepsilon\rceil+4$.\footnote{To compute the list length exactly, we take $1/2-\varepsilon=u/v$ for fixed positive integers $u,v$ with $2u<v$. For $v=2u+1$, we have $\varepsilon=1/(2v)$, which can be arbitrarily small.} For each odd prime $p$, let $d=p^a$ and $q=d^2$. Throughout the construction, asymptotic notation refers to $p\to\infty$ through odd primes, with constants allowed to depend on $\varepsilon$.

Take the monic irreducible polynomial $\varphi\in\mathbb F_p[T]$ of degree $2a$ whose coefficient sequence, from constant to leading term, is lexicographically first, and represent the field of order $q$ as $\Fq=\mathbb F_p[T]/(\varphi)$. Write $\Fq^*=\Fq\setminus\{0\}$ and let $\zeta$ be the image of $T$. Each field element has a unique expression in $1,\zeta,\ldots,\zeta^{2a-1}$ with coefficients in $\{0,\ldots,p-1\}$. Reading these coefficients as base-$p$ digits, with the constant coefficient least significant, gives its number in $\{0,\ldots,q-1\}$. Set $\ell=\lceil\log q\rceil$ and encode each field element by the $\ell$-bit binary representation of its number.

For $j\ge0$, let $\mathcal V_j$ be the space of degree-$j$ homogeneous forms over $\Fq$ in $X,Y$, including the zero form. Its ordered coefficients are those of $X^rY^{j-r}$ for $r=0,\ldots,j$, so $\dim\mathcal V_j=j+1$. Write $\bv=(X,Y)^\top$. Substitution of a vector in $\Fq^2$ gives the value of a form. Let $\SL_2(\Fq)=\{\mathbf G\in\Fq^{2\times2}:\det\mathbf G=1\}$, with identity matrix $\mathbf I$. For $\mathbf G\in\SL_2(\Fq)$, substituting $\mathbf G\bv$ for $\bv$ gives a form of the same degree. For vectors and matrices of forms, substitution is entrywise.

\paragraph{Projective points.}\label{sec:forms}
For $(x,y)\in\Fq^2\setminus\{(0,0)\}$, write $[x:y]=\{(cx,cy):c\in\Fq^*\}$. The projective line is
\[
 \mathcal P=\mathbb P^1(\Fq)=\{[x:y]:(x,y)\in\Fq^2\setminus\{(0,0)\}\}.
\]
If $y\ne0$, then $[x:y]=[x/y:1]$. Otherwise $[x:y]=[1:0]$. These $q+1$ points are distinct. Give $[\theta:1]$ the number of $\theta$ and give $[1:0]$ the number $q$. For each $u\in\mathcal P$, choose its representative
\[
 \bv_{[\theta:1]}=(\theta,1)^\top,\qquad \bv_{[1:0]}=(1,0)^\top.
\]
A nonzero degree-$j$ form has at most $j$ zeros in $\mathcal P$. If its restriction at $Y=1$ has degree $j'$, it has at most $j'$ finite zeros, and $[1:0]$ is a zero only if $j'<j$.

For $\mathbf G\in\SL_2(\Fq)$, let $\mathbf Gu$ be the point represented by $\mathbf G\bv_u$. This point is independent of the representative of $u$, since $\mathbf G(c\bv_u)=c\mathbf G\bv_u$ for $c\in\Fq^*$. Let $\mathsf c(\mathbf G,u)\in\Fq^*$ be the last nonzero entry of $\mathbf G\bv_u$. Then
\begin{equation}\label{eq:cocycle}
 \mathbf G\bv_u=\mathsf c(\mathbf G,u)\bv_{\mathbf Gu},\qquad
 \mathsf c(\mathbf G_2\mathbf G_1,u)=\mathsf c(\mathbf G_1,u)\mathsf c(\mathbf G_2,\mathbf G_1u).
\end{equation}

\paragraph{Subgroups of order $p$.}\label{sec:subgroups}
For $u=[\theta:1]$, set $\mathbf S_u=\bigl(\begin{smallmatrix}\theta&-1\\1&0\end{smallmatrix}\bigr)$. For $u=[1:0]$, set $\mathbf S_u=\mathbf I$. Thus $\mathbf S_u\in\SL_2(\Fq)$ and $\mathbf S_u(1,0)^\top=\bv_u$. Call $\sigma\in\Fq^*$ canonical if its first nonzero coefficient in the basis $1,\zeta,\ldots,\zeta^{2a-1}$ is $1$. Each set $\{r\sigma:r\in\mathbb F_p^*\}$ has one canonical element. Define
\[
 \mathcal I=\{(u,\sigma):u\in\mathcal P,\ \sigma\in\Fq^*\text{ is canonical}\},
 \qquad |\mathcal I|=\frac{(q+1)(q-1)}{p-1}.
\]
Order $\mathcal I$ first by the number of $u$ and then by the number of $\sigma$, and number its members from $0$ to $|\mathcal I|-1$. For $(u,\sigma)\in\mathcal I$, set
\[
 \mathbf G_{u,\sigma}=\mathbf S_u\begin{pmatrix}1&\sigma\\0&1\end{pmatrix}\mathbf S_u^{-1},
 \qquad \mathcal H_{u,\sigma}=\{\mathbf G_{u,\sigma}^r:r\in\mathbb F_p\}.
\]
The powers use the representatives $0,\ldots,p-1$ of $r\in\mathbb F_p$. In coordinates $(U,V)^\top=\mathbf S_u^{-1}\bv$, this group acts by $(U,V)\mapsto(U+r\sigma V,V)$. Hence it has order $p$, fixes $u$, and has orbits of size $p$ on the other $q$ points. Every nonidentity element has $u$ as its unique fixed point. The group and $u$ determine $\mathbb F_p\sigma$, so distinct pairs give distinct groups. We identify $(u,\sigma)$ with $\mathcal H_{u,\sigma}$, and write $u_{\mathcal H}=u$ and $\mathbf G_{\mathcal H}=\mathbf G_{u,\sigma}$.

\paragraph{A single query.}\label{sec:test}
Write $\mathcal V_j^2$ for the space of two-entry column vectors of forms
and $\mathcal V_j^{2\times2}$ for the space of $2\times2$ matrices of forms.
Alice's input space and the query space are
\[
 \mathcal X=\mathcal V_{2d}^2,\qquad
 \mathcal J=\mathcal V_d^{2\times2}\times\mathcal V_{2d}^2,\qquad
 \mathcal Z=\mathcal I\times\mathcal J.
\]
A query $z=(\mathcal H,\mathbf B,\mathbf b)\in\mathcal Z$ is legal if
$\det\mathbf B$ is not the zero form. Let $\mathcal Z_{\leg}$ be the set of
legal queries.

For a $2\times2$ matrix $\mathbf M=(m_{ij})$ with entries in $\Fq[X,Y]$,
its adjugate is
\[
 \adj(\mathbf M)=\begin{pmatrix}m_{22}&-m_{12}\\-m_{21}&m_{11}\end{pmatrix},
 \qquad \mathbf M\adj(\mathbf M)=\det(\mathbf M)\mathbf I.
\]
Fix $\mathbf a\in\mathcal X$ and $z=(\mathcal H,\mathbf B,\mathbf b)\in\mathcal Z$.
For $\mathbf G\in\SL_2(\Fq)$, define
\begin{equation}\label{eq:discrepancy}
 \mathbf e_{\mathbf G}=\det\mathbf B(\bv)(\mathbf a+\mathbf b)(\mathbf G\bv)
 -\mathbf B(\mathbf G\bv)\adj\bigl(\mathbf B(\bv)\bigr)(\mathbf a+\mathbf b)(\bv)\in\mathcal V_{4d}^2.
\end{equation}
\begin{definition}[Single test]\label{def:test}
The test $\f:\mathcal X\times\mathcal Z\to\{0,1\}$ satisfies $\f(\mathbf a;z)=1$ exactly when $z$ is legal and $\mathbf e_{\mathbf G_{\mathcal H}}=\mathbf0$.
\end{definition}

For a legal query $z=(\mathcal H,\mathbf B,\mathbf b)$ and $\mathbf a\in\mathcal X$,
set $\mathbf r=\mathbf B^{-1}(\mathbf a+\mathbf b)\in\Fq(X,Y)^2$, where
$\Fq(X,Y)$ is the fraction field of $\Fq[X,Y]$.
The polynomial test checks whether the group fixes both entries of $\mathbf r$.

\begin{lemma}\label{lem:test-meaning}
For every $\mathbf G\in\SL_2(\Fq)$, $\mathbf e_{\mathbf G}=\mathbf0$ if and only if $\mathbf r(\mathbf G\bv)=\mathbf r(\bv)$. In particular, $\f(\mathbf a;z)=1$ if and only if $\mathbf r(\mathbf G\bv)=\mathbf r(\bv)$ holds for every $\mathbf G\in\mathcal H$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:test-meaning}]
The identity $\mathbf B\adj(\mathbf B)=\det(\mathbf B)\mathbf I$ gives
\begin{equation}\label{eq:matrix-test}
 \det\mathbf B(\bv)\,\mathbf B(\mathbf G\bv)
 \bigl(\mathbf r(\mathbf G\bv)-\mathbf r(\bv)\bigr)=\mathbf e_{\mathbf G}.
\end{equation}
Both $\det\mathbf B(\bv)$ and $\det\mathbf B(\mathbf G\bv)$ are nonzero forms, so the matrix factor is invertible over $\Fq(X,Y)$. The first equivalence follows. Since $\mathbf G_{\mathcal H}$ generates $\mathcal H$, invariance under this generator gives invariance under every group element.
\end{proof}

\paragraph{Bob's list.}
Each vertex of the walk specifies a query. Bob encodes the starting
vertex and one of eight edge labels per step. To assign queries to
vertices, we first number the elements of $\mathcal J$.

For $(\mathbf B,\mathbf b)\in\mathcal J$, read the four entries of $\mathbf B$ row by row, then the two entries of $\mathbf b$, and within each form use the coefficient order above. Read the resulting field-element numbers as base-$q$ digits from least to most significant. This numbers $\mathcal J$ from $0$ to $|\mathcal J|-1$.

The following list construction applies to any finite nonempty sets $\mathcal I,\mathcal J$ numbered from zero. Put $\mathcal Z=\mathcal I\times\mathcal J$. If $i\in\mathcal I$ and $j\in\mathcal J$ have numbers $r_1,r_2$, give $(i,j)$ the number $r_1+|\mathcal I|r_2$. Set $m=|\mathcal Z|=|\mathcal I||\mathcal J|$. The map $\dec:\mathbb Z/m\mathbb Z\to\mathcal Z$ sends the residue with representative $r\in\{0,\ldots,m-1\}$ to the query numbered $r$. Its two components have numbers $r\bmod|\mathcal I|$ and $\lfloor r/|\mathcal I|\rfloor$, so $\dec$ is a bijection.

Write $\mathbf s=(\mathbf s(1),\mathbf s(2))^\top\in(\mathbb Z/m\mathbb Z)^2$ and set
\[
 \mathbf T_1=\begin{pmatrix}1&2\\0&1\end{pmatrix},\qquad
 \mathbf T_2=\begin{pmatrix}1&0\\2&1\end{pmatrix}.
\]
Define eight permutations of $(\mathbb Z/m\mathbb Z)^2$ by
\[
 \mathsf t_0(\mathbf s)=\mathbf T_1\mathbf s,\quad
 \mathsf t_1(\mathbf s)=\mathbf T_1\mathbf s+(1,0)^\top,\quad
 \mathsf t_2(\mathbf s)=\mathbf T_2\mathbf s,\quad
 \mathsf t_3(\mathbf s)=\mathbf T_2\mathbf s+(0,1)^\top,
\]
and $\mathsf t_{4+r}=\mathsf t_r^{-1}$ for $0\le r<4$, with all operations modulo $m$. These permutations give the eight edges at each vertex of the Gabber--Galil graph in Hoory--Linial--Wigderson~\cite[Construction~8.1]{expander}.

For $t\ge1$, let $\mathcal Y=(\mathbb Z/m\mathbb Z)^2\times\{0,\ldots,7\}^{t-1}$. Each $y=(\mathbf s_1;c_1,\ldots,c_{t-1})\in\mathcal Y$ specifies $\mathbf s_{l+1}=\mathsf t_{c_l}(\mathbf s_l)$ for $1\le l<t$ and queries $z_l(y)=\dec(\mathbf s_l(1))$ for $l\in[t]$.

\begin{definition}[List function]\label{def:list}
For any $\f:\mathcal X\times\mathcal Z\to\{0,1\}$, define its length-$t$ list function $\F:\mathcal X\times\mathcal Y\to\{0,1\}$ for
$x\in\mathcal X$ and $y\in\mathcal Y$ by
\begin{equation}\label{eq:list-function}
 \F(x;y)=\bigvee_{l=1}^t\f\bigl(x;z_l(y)\bigr).
\end{equation}
\end{definition}

We now encode~\eqref{eq:list-function} on bit strings with $\f$ as in
Definition~\ref{def:test}.

\subsection{The Function Construction}\label{sec:encoding}

The four degree-$d$ forms of $\mathbf B$ and the two degree-$2d$ forms of $\mathbf b$ have $8d+6$ coefficients, so $m=|\mathcal I|q^{8d+6}$. Set
\[
 n_p=4\lceil\log m\rceil,\qquad t=\lfloor n_p^{1/2-\varepsilon}\rfloor.
\]
The lengths $n_p$ increase strictly with $p$. Indeed, $|\mathcal I|=\sum_{j=0}^{4a-1}p^j$ increases, and $q^{8d+6}$ more than doubles at each successive prime. Also $n_p\ge d\ge p$.

The smallest such length is $n_3$, for $p=3$. Given $n\ge n_3$, choose the
largest odd prime $p$ with $n_p\le n$ and read only the first $n_p$ bits
of each string. We verify the encoding lengths below.

For $\mathbf x\in\{0,1\}^n$, split its first $2(2d+1)\ell$ bits into $2(2d+1)$ pieces of $\ell$ bits. Call $\mathbf x$ legal if every piece represents an integer less than $q$. These integers give the field coefficients of the first and second components of a unique $\mathbf a\in\mathcal X$, in their specified order.

For $\mathbf y\in\{0,1\}^n$, read its first $2\lceil\log m\rceil$ bits as two integers of $\lceil\log m\rceil$ bits each. Call $\mathbf y$ legal if both integers are less than $m$. They give the two coordinates of $\mathbf s_1$. The next $3(t-1)$ bits give $c_1,\ldots,c_{t-1}$ in consecutive three-bit pieces. Thus a legal $\mathbf y$ determines $y\in\mathcal Y$. All unused bits are ignored.

\Needspace{9\baselineskip}
\begin{definition}[The function $\F_n$]\label{def:F}
For $n<n_3$, set $\F_n\equiv0$. For $n\ge n_3$, define
\[
 \F_n(\mathbf x,\mathbf y)=
 \begin{cases}
  \displaystyle\bigvee_{l=1}^t \f\bigl(\mathbf a;z_l(y)\bigr)
    &\text{if $\mathbf x,\mathbf y$ are legal encodings of $\mathbf a,y$,}\\
  0 &\text{otherwise.}
 \end{cases}
\]
\end{definition}

Given legal encodings, evaluation requires only the $t$ queries along the walk.
\begin{lemma}[Explicitness]\label{lem:explicit} There is 
a deterministic algorithm  evaluating $\F_n$ in $\operatorname{poly}(n)$ time.
\end{lemma}

Section~\hyperlink{proof:lem:explicit}{\ref*{sec:evaluation}} gives this algorithm and proves Lemma~\ref{lem:explicit}.

The quantum protocol sends $k=\lceil\log(100t)/\log(p/2)\rceil$ copies
of a state. The next lemma bounds $k$ and the encoding lengths.
Part~(6) lets us analyze both protocols at length $n_p$.

\begin{lemma}[Parameters]\label{lem:parameters}
The following bounds hold for odd primes $p$.
\begin{enumerate}
\item As $p\to\infty$, $n_p=(64a+o(1))p^a\log p$, $\log n_p=(a+o(1))\log p$, and $t\to\infty$.
\item For sufficiently large $p$, $k\le a$.
\item As $p\to\infty$, $p^2t^2=o(d)$ and $td/q\to0$.
\item Both encoding lengths $2(2d+1)\ell$ and $2\lceil\log m\rceil+3(t-1)$ are less than $n_p$.
\item We have $q/p>2d$ and $8dp\le q+1$.
\item For $n\ge n_3$ and $p$ as in Definition~\ref{def:F}, we have
$n_p=(1-o(1))n$ as $n\to\infty$. The functions $\F_n$ and $\F_{n_p}$ have
equal communication costs in all three models for every $0<\delta<1/2$.
\end{enumerate}
\end{lemma}

We prove Lemma~\ref{lem:parameters} in Section~\hyperlink{proof:lem:parameters}{\ref*{sec:lengths}}.

To design both protocols, we study how the group of each query acts
on the graph of Alice's polynomial evaluations.

\Needspace{15\baselineskip}
\subsection{Symmetry of the Single Test}\label{sec:symmetry}\label{sec:symmetry-real}

Fix a legal query and a nonidentity element of its group. If the query
passes, the element maps almost every point of the graph back to the graph.
If the query fails, it maps almost none back. We state this property for
general tables before proving it for our test.

Let $\mathcal X,\mathcal P,\mathcal A,\mathcal I,\mathcal J$ be finite nonempty sets.
Each $x\in\mathcal X$ specifies a table $\mathsf e_x:\mathcal P\to\mathcal A$
with graph $\mathcal G_x=\{(u,\mathsf e_x(u)):u\in\mathcal P\}$.
Let $\mathcal Z_\leg\subseteq\mathcal Z=\mathcal I\times\mathcal J$ be the set of legal queries.

Fix a prime $p$. For each $i\in\mathcal I$, fix a group $\mathcal H_i$ of order
$p$ with identity $1$, a generator $g_i$, and an action on $\mathcal P$
written $u\mapsto g\cdot u$ for $g\in\mathcal H_i$.
Each legal $z=(i,j)$ specifies a group action
$\mathsf{act}_z:\mathcal H_i\times\mathcal P\times\mathcal A\to\mathcal P\times\mathcal A$
with $\mathsf{act}_z(g,u,\alpha)=(g\cdot u,\alpha')$ for some
$\alpha'\in\mathcal A$. We give the second coordinate for our test in
\eqref{eq:twisted-action}.
For $x\in\mathcal X$, legal $z=(i,j)$, and $g\in\mathcal H_i$, let
\[
 \mathcal M_{x,z,g}=\{u\in\mathcal P:\mathsf{act}_z(g,u,\mathsf e_x(u))\in\mathcal G_x\}.
\]

\begin{definition}[Symmetry test]\label{def:symmetry}
For $0\le\rho\le1$, a function $\f:\mathcal X\times\mathcal Z\to\{0,1\}$ is a symmetry test with parameters $(p,\rho)$ if it is zero on every illegal query and, for every $x\in\mathcal X$, legal $z=(i,j)$, and $g\in\mathcal H_i\setminus\{1\}$,
\[
 \f(x;z)=1\Longrightarrow |\mathcal M_{x,z,g}|\ge(1-\rho)|\mathcal P|,
 \qquad
 \f(x;z)=0\Longrightarrow |\mathcal M_{x,z,g}|\le\rho|\mathcal P|.
\]
\end{definition}

For the test in Definition~\ref{def:test}, take $\mathcal P=\mathbb P^1(\Fq)$,
$\mathcal A=\Fq^2$, and $\mathsf e_{\mathbf a}(u)=\mathbf a(\bv_u)$.
\begin{lemma}\label{lem:symmetry-real}
The function $\f$ of Definition~\ref{def:test} is a symmetry test with parameters $(p,8d/(q+1))$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:symmetry-real}]
For a legal query $z=(\mathcal H,\mathbf B,\mathbf b)$, the group $\mathcal H$ acts on $\mathcal P$ by $u\mapsto\mathbf Gu$ for $\mathbf G\in\mathcal H$. Let
$\mathcal E_z=\{u\in\mathcal P:\det\mathbf B(\bv_u)=0\}$.
For each $u\in\mathcal P$, define a bijection $\mathsf r_{z,u}:\Fq^2\to\Fq^2$ by
\[
 \mathsf r_{z,u}(\mathbf w)=
 \begin{cases}
 \mathbf B(\bv_u)^{-1}(\mathbf w+\mathbf b(\bv_u))&u\notin\mathcal E_z,\\
 \mathbf w&u\in\mathcal E_z.
 \end{cases}
\]
Its inverse sends $\mathbf w$ to $\mathbf B(\bv_u)\mathbf w-\mathbf b(\bv_u)$ for $u\notin\mathcal E_z$ and fixes $\mathbf w$ otherwise. For $\mathbf G\in\mathcal H$, set
\begin{equation}\label{eq:twisted-action}
 \mathsf{act}_z(\mathbf G,u,\mathbf w)
 =\bigl(\mathbf Gu,\mathsf r_{z,\mathbf Gu}^{-1}(\mathsf c(\mathbf G,u)^{-d}\mathsf r_{z,u}(\mathbf w))\bigr).
\end{equation}
By \eqref{eq:cocycle}, $(u,\mathbf w)\mapsto(\mathbf Gu,\mathsf c(\mathbf G,u)^{-d}\mathbf w)$ is an action. Conjugating it by $(u,\mathbf w)\mapsto(u,\mathsf r_{z,u}(\mathbf w))$ gives \eqref{eq:twisted-action}, so this is an action with first component $\mathbf Gu$.

Illegal queries give $\f=0$. For the fixed legal query, take any $\mathbf a\in\mathcal X$ and $\mathbf G\in\mathcal H\setminus\{\mathbf I\}$. Since $\det\mathbf B$ is a nonzero degree-$2d$ form, $\mathcal E_z$ has at most $2d$ points. Thus $\mathcal P_0=\{u\in\mathcal P:u\notin\mathcal E_z,\ \mathbf Gu\notin\mathcal E_z\}$ has complement of size at most $4d$. Let $\mathbf r=\mathbf B^{-1}(\mathbf a+\mathbf b)$. Homogeneity gives $\mathbf r(c\bv)=c^d\mathbf r(\bv)$ for $c\in\Fq^*$. For $u\in\mathcal P_0$, \eqref{eq:cocycle} and \eqref{eq:twisted-action} therefore give
\begin{equation}\label{eq:match}
 u\in\mathcal M_{\mathbf a,z,\mathbf G}
 \iff \mathbf r(\bv_{\mathbf Gu})=\mathsf c(\mathbf G,u)^{-d}\mathbf r(\bv_u)
 \iff \mathbf r(\mathbf G\bv_u)=\mathbf r(\bv_u).
\end{equation}
If $\f(\mathbf a;z)=1$, Lemma~\ref{lem:test-meaning} gives invariance under $\mathbf G$, so every $u\in\mathcal P_0$ matches. If $\f(\mathbf a;z)=0$, then $\mathbf r(\mathbf G\bv)\ne\mathbf r(\bv)$, since the nonidentity $\mathbf G$ generates the prime-order group $\mathcal H$. By Lemma~\ref{lem:test-meaning}, one component of $\mathbf e_{\mathbf G}$ is a nonzero degree-$4d$ form. Equations~\eqref{eq:matrix-test} and \eqref{eq:match} show that each matching $u\in\mathcal P_0$ is a zero of that component. Hence
\[
 \f(\mathbf a;z)=1\Longrightarrow |\mathcal M_{\mathbf a,z,\mathbf G}|\ge q+1-4d,\qquad
 \f(\mathbf a;z)=0\Longrightarrow |\mathcal M_{\mathbf a,z,\mathbf G}|\le8d.
\]
Since $|\mathcal P|=q+1$, these bounds give the claim.
\end{proof}

For the uniform superposition over the graph, the inner product with
its image under a group element equals the fraction of matching points.
Bob uses this identity to test each query.

\Needspace{14\baselineskip}
\section{One-Way Quantum Protocol}\label{sec:upper}

In the one-way quantum protocol for $\F_n$, Alice sends copies of the
uniform superposition over her graph. Bob tests the queries in order,
reusing the message after each rejection.

\begin{theorem}\label{thm:quantum-upper-concrete}
The quantum communication complexity without prior entanglement is  $\Qow(\F_n)=O_\varepsilon(\log n)$.
\end{theorem}

The proof of Theorem~\hyperlink{proof:thm:quantum-upper-concrete}{\ref*{thm:quantum-upper-concrete}}
follows the next lemma on successive measurements.

\paragraph{Reusing the message.}\label{sec:sequential}
A rejection can change the state. To bound the probability of any
failure, it suffices to analyze each measurement on the initial state.
Let $|\varphi_0\rangle$ be a unit vector and, for an integer $s\ge1$, let
$\bPi_1,\ldots,\bPi_s$ be self-adjoint projections on the same space.
Write $\mathbf I$ for the identity operator on the space. Set
$|\varphi_l\rangle=\bPi_l|\varphi_{l-1}\rangle$ for $l\in[s]$. In the successive measurements $\{\bPi_l,\mathbf I-\bPi_l\}$, the probability of obtaining the first outcome every time is $\||\varphi_s\rangle\|^2$.

\begin{lemma}\label{lem:sequential}
The failure probability satisfies
\[
 1-\bigl\||\varphi_s\rangle\bigr\|^2\le4\sum_{l=1}^s\bigl\|(\mathbf I-\bPi_l)|\varphi_0\rangle\bigr\|^2.
\]
\end{lemma}

We prove Lemma~\hyperlink{proof:lem:sequential}{\ref*{lem:sequential}} at the end of this section.

\begin{proof}[Proof of Theorem~\ref{thm:quantum-upper-concrete}]\hypertarget{proof:thm:quantum-upper-concrete}{}
Choose $p$ as in Definition~\ref{def:F}. Recall that $\F_n$ evaluates the
length-$t$ list function $\F$ on legal encodings. By
Lemma~\ref{lem:symmetry-real}, the single test $\f$ is a symmetry test
with $\rho=8d/(q+1)$. For $k=\lceil\log(100t)/\log(p/2)\rceil$,
parts~(2) and~(5) of Lemma~\ref{lem:parameters} give, for all sufficiently large $n$,
\[
 p\rho\le1,\qquad k\le a,\qquad k\rho\le 8ad/q\le 1/20.
\]

\paragraph{Protocol for the list function.}\label{sec:quantum-protocol}
Bob tests a query by projecting onto the states fixed by its group.
Write $x=\mathbf a\in\mathcal X$ for Alice's pair of forms, so
$\mathsf e_x(u)=\mathbf a(\bv_u)$. Bob's input $y\in\mathcal Y$ gives the
queries $z_l=z_l(y)$ for $l\in[t]$. Number $\mathcal P$ and $\mathcal A$ from zero in fixed orders. Encode $u\in\mathcal P$ and $\alpha\in\mathcal A$ by their binary numbers in registers of $\lceil\log|\mathcal P|\rceil$ and $\lceil\log|\mathcal A|\rceil$ qubits, denoting the basis states by $|u\rangle$ and $|\alpha\rangle$.
Write $|u,\alpha\rangle=|u\rangle\otimes|\alpha\rangle$ for the joint basis
state and $\mathbf M^\dagger$ for the conjugate transpose of an operator
$\mathbf M$ in such a basis.

\begin{enumerate}
\item Alice sends $k$ copies of $|\psi_x\rangle=|\mathcal P|^{-1/2}\sum_{u\in\mathcal P}|u\rangle|\mathsf e_x(u)\rangle$.
\item For each legal query $z=(i,j)$ and $g\in\mathcal H_i$, Bob uses the permutation $\mathbf U_{z,g}|u,\alpha\rangle=|\mathsf{act}_z(g,u,\alpha)\rangle$, extended by the identity on unused basis states. Define $\bPi_z=p^{-1}\sum_{g\in\mathcal H_i}\mathbf U_{z,g}$. Since these operators form a group representation, $\bPi_z^\dagger=\bPi_z$ and $\bPi_z^2=\bPi_z$.
\item For $l=1,\ldots,t$, Bob skips $z_l$ if it is illegal. Otherwise he measures the current state using $\{\bPi_{z_l}^{\otimes k},\mathbf I-\bPi_{z_l}^{\otimes k}\}$. On the first outcome he outputs $1$ and stops. On the second he continues with the post-measurement state. If no query is accepted, he outputs $0$.
\end{enumerate}

\paragraph{Error probability.}
For a legal $z=(i,j)$, let $\beta_z=\langle\psi_x|\bPi_z|\psi_x\rangle$. Orthogonality of the basis gives
\[
 \beta_z=\frac1p\sum_{g\in\mathcal H_i}\frac{|\mathcal M_{x,z,g}|}{|\mathcal P|}.
\]
The identity term is $1$. By Definition~\ref{def:symmetry}, $\f(x;z)=1$ implies $1-\beta_z\le\rho$, while $\f(x;z)=0$ implies $\beta_z\le1/p+\rho\le2/p$. Thus the probability that $k$ fresh copies pass the test is $\beta_z^k$, with
\[
 \f(x;z)=1\Longrightarrow 1-\beta_z^k\le k\rho,\qquad
 \f(x;z)=0\Longrightarrow \beta_z^k\le(2/p)^k\le1/(100t).
\]
If $\F(x;y)=1$, let $l^*=\min\{l:\f(x;z_l)=1\}$. Applying Lemma~\ref{lem:sequential} to the rejection projectors for legal queries before $l^*$ and the acceptance projector at $l^*$ bounds the error by
\[
 4\left[\sum_{l<l^*,\ z_l\in\mathcal Z_{\leg}}\beta_{z_l}^k+
 (1-\beta_{z_{l^*}}^k)\right]\le4(1/100+k\rho)<1/3.
\]
If $\F(x;y)=0$, the same lemma applied to the rejection projectors for all legal queries bounds the error by $4/100<1/3$.

\paragraph{Communication cost.}
Alice sends all $k$ copies in a single message. Since
$|\mathcal P|=q+1\le 2^\ell$ and $|\mathcal A|=q^2$, this gives
\[
 \Qow(\F)\le k\bigl(\lceil\log|\mathcal P|\rceil+\lceil\log|\mathcal A|\rceil\bigr)
 \le 3k\ell.
\]
For $\F_n$, Alice sends $|0\rangle$ if her encoding is illegal and
$|1\rangle\otimes|\psi_x\rangle^{\otimes k}$ otherwise. Bob reads the
first qubit in the computational basis. He outputs $0$ if either
encoding is illegal and runs the list protocol otherwise.
By Lemma~\ref{lem:parameters}(1), $\ell=O_\varepsilon(\log n_p)$.
Using part~(6) of the same lemma and $k\le a$, we obtain
\[
 \Qow(\F_n)=\Qow(\F_{n_p})\le 1+3k\ell=O_\varepsilon(\log n).
 \qedhere
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sequential}]\hypertarget{proof:lem:sequential}{}
For $l\in[s]$, set $|\varphi'_l\rangle=(\mathbf I-\bPi_l)|\varphi_{l-1}\rangle$. Let $w=1-\||\varphi_s\rangle\|^2$. Orthogonality gives $w=\sum_l\||\varphi'_l\rangle\|^2$ and $|\varphi_0\rangle-|\varphi_s\rangle=\sum_l|\varphi'_l\rangle$. Also $2\operatorname{Re}\langle\varphi_0|(|\varphi_0\rangle-|\varphi_s\rangle)\ge w$ and $\langle\varphi_0|\bPi_l|\varphi'_l\rangle=0$. Cauchy--Schwarz yields
\[
 w\le2\Bigl(\sum_l\| (\mathbf I-\bPi_l)|\varphi_0\rangle\|^2\Bigr)^{1/2}w^{1/2}.
\]
For $w>0$, divide by $\sqrt w$ and square. The bound is immediate for $w=0$.
\end{proof}

We next ask how much classical communication the same list requires
when the parties can interact without a round limit.

\section{Classical Communication Lower Bound}\label{sec:lower}

We prove that the classical cost grows at least linearly with the
list length $t$. As before, $\F$ is the list function for the test
in Definition~\ref{def:test}.

\begin{theorem}\label{thm:classical-lower}
For all sufficiently large odd primes $p$, $\Rint(\F)\ge0.0095t$. For sufficiently large $n$, $\Rint(\F_n)=\Omega_\varepsilon(n^{1/2-\varepsilon})$.
\end{theorem}

We prove Theorem~\hyperlink{proof:thm:classical-lower}{\ref*{thm:classical-lower}} after two lemmas on the distribution of a single query.

\paragraph{Two distributions on a single query.}\label{sec:planting-real}
We compare a query drawn independently of Alice's input with one
chosen to pass the test with high probability. Both queries will be
uniform when viewed in isolation.

For $\mathcal H\in\mathcal I$, let $\mathcal V_d^{\mathcal H}=\{h\in\mathcal V_d:h(\mathbf G\bv)=h(\bv)\text{ for every }\mathbf G\in\mathcal H\}$. Let $\lambda_1=\upsilon_{\mathcal X}\otimes\upsilon_{\mathcal Z}$ be the product law of an independent uniform input and query.

\begin{definition}[Planted distribution]\label{def:planting-real}
Draw $\mathbf a\in\mathcal X$, $\mathcal H\in\mathcal I$, and $\mathbf B\in\mathcal V_d^{2\times2}$ independently and uniformly. Given $\mathcal H$, draw $\mathbf h\in(\mathcal V_d^{\mathcal H})^2$ uniformly and independently of $\mathbf a,\mathbf B$. Set $\mathbf b=\mathbf B\mathbf h-\mathbf a$ and $z=(\mathcal H,\mathbf B,\mathbf b)$. Let $\mu_1$ be the distribution of $(\mathbf a,z)$.
\end{definition}

\begin{lemma}\label{lem:planting-real}
The marginals of $\mu_1$ on $\mathcal X$ and $\mathcal Z$ are $\upsilon_{\mathcal X}$ and $\upsilon_{\mathcal Z}$, respectively. Moreover, $\mu_1[\f=0]\le2/q$ and $\lambda_1[\f=1]\le q^{-2(p-1)}$.
\end{lemma}

We prove Lemma~\hyperlink{proof:lem:planting-real}{\ref*{lem:planting-real}} at the end of this section.

Fixing the coins and the transcript restricts Alice's input to a set
$\mathcal S\subseteq\mathcal X$. For nonempty $\mathcal S$, let
$\mu_1(z\mid\mathbf a\in\mathcal S)$ denote the law of the planted
query conditioned only on $\mathbf a\in\mathcal S$. We need this law
to remain close to uniform whenever $\mathcal S$ is sufficiently large.

\begin{lemma}[Stability]\label{lem:stability}
Fix $\delta>0$. For all sufficiently large $p$, every $\mathcal S\subseteq\mathcal X$ with $\upsilon_{\mathcal X}(\mathcal S)\ge\ee^{-t}$ satisfies $\TV\bigl(\mu_1(z\mid\mathbf a\in\mathcal S),\upsilon_{\mathcal Z}\bigr)\le\delta$.
\end{lemma}

Section~\hyperlink{proof:lem:stability}{\ref*{sec:stability-proof}} proves Lemma~\ref{lem:stability} by reducing
to subsets of $\mathcal S$ on which Alice's polynomials have fixed remainders.

\paragraph{Distinguishing the two lists.}
Planting one query makes the list much more likely to pass.
A short protocol cannot detect this change. Concentration along the walk
and Lemma~\ref{lem:stability} keep the joint distributions of Bob's input
and the transcript close in total variation.

\begin{proof}[Proof of Theorem~\ref{thm:classical-lower}]\hypertarget{proof:thm:classical-lower}{}
Fix $p$ large enough that $t\ge6000$, $2/q\le1/100$, $tq^{-2(p-1)}\le1/100$, and Lemma~\ref{lem:stability} holds with $\delta=1/24$. Suppose a protocol for $\F$ has cost $c\le0.0095t$ and error at most $1/3$. Recall that $z_l(y)$ is the $l$th query of the walk $y$.

\paragraph{Step 1. Input distributions.}
Draw $(\mathbf a,y)$ from $\lambda_t$ by choosing $\mathbf a\sim\upsilon_{\mathcal X}$ and $y\sim\upsilon_{\mathcal Y}$ independently. Draw from $\mu_t$ by choosing $y\sim\upsilon_{\mathcal Y}$, choosing $l\in[t]$ uniformly, and then drawing $\mathbf a$ according to $\mu_1(\mathbf a\mid z=z_l(y))$. Each step permutes the vertices for every fixed edge label. Thus a uniform start keeps every vertex uniform, and the bijection $\dec$ makes each $z_l(y)$ uniform on $\mathcal Z$. This is also the query marginal of $\mu_1$ by Lemma~\ref{lem:planting-real}. Thus each $(\mathbf a,z_l(y))$ under $\lambda_t$ has law $\lambda_1$, while the selected pair under $\mu_t$ has law $\mu_1$. Lemma~\ref{lem:planting-real} and the choice of $p$ yield
\begin{equation}\label{eq:list-yes-no}
 \lambda_t[\F=1]\le t\lambda_1[\f=1]\le\frac1{100},
 \qquad \mu_t[\F=1]\ge\mu_1[\f=1]\ge\frac{99}{100}.
\end{equation}
Write $\Pr_{\mu_t}[\text{accept}]$ and $\Pr_{\lambda_t}[\text{accept}]$ for
the probabilities that Bob outputs $1$ under the respective input laws,
averaging also over the public coins. By~\eqref{eq:list-yes-no}, the
protocol's pointwise error bound gives
\begin{equation}\label{eq:acceptance-gap}
 \Pr_{\mu_t}[\text{accept}]-\Pr_{\lambda_t}[\text{accept}]
 \ge\frac23\cdot\frac{99}{100}-\Bigl(\frac13+\frac23\cdot\frac1{100}\Bigr)=\frac8{25}.
\end{equation}

\paragraph{Step 2. Leaf distributions.}
Fix all coins. Bob's output now depends only on the leaf and his input,
so their joint distribution determines the acceptance probability.
The transcripts $\tau$ partition $\mathcal X\times\mathcal Y$
into at most $2^c$ nonempty rectangles $\mathcal X_\tau\times\mathcal Y_\tau$. Write $\pi_\lambda,\pi_\mu$ for the laws of the leaf and $y$ under $\lambda_t,\mu_t$. Given $y\in\mathcal Y_\tau$, the probability of reaching $\tau$ under $\mu_t$ is $t^{-1}\sum_l\mu_1(\mathbf a\in\mathcal X_\tau\mid z=z_l(y))$. Define
\[
 \mathsf u_\tau(z)=\Bigl(1-\frac{\mu_1(\mathbf a\in\mathcal X_\tau\mid z)}{\upsilon_{\mathcal X}(\mathcal X_\tau)}\Bigr)_+,
 \qquad
 \mathsf u_{\tau,t}(y)=\frac1t\sum_{l=1}^t\mathsf u_\tau\bigl(z_l(y)\bigr).
\]
Convexity of the positive part gives
\begin{equation}\label{eq:leaf-tv}
\begin{aligned}
 \TV(\pi_\lambda,\pi_\mu)
 &=\sum_\tau\E_{y\sim\upsilon_{\mathcal Y}}\Bigl[\mathbf 1_{\{y\in\mathcal Y_\tau\}}
   \Bigl(\upsilon_{\mathcal X}(\mathcal X_\tau)-\frac1t\sum_l\mu_1\bigl(\mathbf a\in\mathcal X_\tau\mid z=z_l(y)\bigr)\Bigr)_+\Bigr]\\
 &\le\sum_\tau\upsilon_{\mathcal X}(\mathcal X_\tau)\,\E_{y\sim\upsilon_{\mathcal Y}}\bigl[\mathbf 1_{\{y\in\mathcal Y_\tau\}}\,\mathsf u_{\tau,t}(y)\bigr].
\end{aligned}
\end{equation}

\paragraph{Step 3. Concentration along the walk.}
To bound~\eqref{eq:leaf-tv}, we compare the walk average
$\mathsf u_{\tau,t}$ with the uniform mean of $\mathsf u_\tau$.
The walk in Section~\ref{sec:list} is stationary and reversible since
each permutation is paired with its inverse. Here $m\ge2$, so
Hoory--Linial--Wigderson~\cite[Theorem~8.2]{expander} bound the
second-largest adjacency eigenvalue by $5\sqrt2$. The transition
matrix therefore has spectral gap at least
\begin{equation}\label{eq:walk-gap}
 \kappa=1-5\sqrt2/8>0.
\end{equation}
This gap gives irreducibility, and the self-loop $\mathsf t_0(\mathbf0)=\mathbf0$
gives aperiodicity.

Léon--Perron~\cite[Theorem~1, (3)]{leon} show the following for a finite ergodic reversible Markov chain in stationarity and a function taking values in $[0,1]$. If its stationary mean plus $\eta>0$ is less than $1$, the probability that the mean of $t$ samples exceeds its stationary mean by at least $\eta$ is at most $\exp[-2(1-\theta_2)t\eta^2/(1+\theta_2)]$, where $\theta_2$ is the maximum of zero and the second-largest eigenvalue of the transition matrix. By~\eqref{eq:walk-gap}, $\theta_2\le1-\kappa$, so $2(1-\theta_2)/(1+\theta_2)\ge\kappa$. Applying the bound to $\mathbf s\mapsto\mathsf u_\tau(\dec(\mathbf s(1)))$ with $\eta=1/4$ gives
\[
 \Pr_{y\sim\upsilon_{\mathcal Y}}\bigl[\mathsf u_{\tau,t}(y)>\E_{\upsilon_{\mathcal Z}}\mathsf u_\tau+1/4\bigr]\le\ee^{-\kappa t/16}.
\]
If the stationary mean plus $1/4$ is at least $1$, the event is empty. Since $\mathsf u_{\tau,t}\le1$, substitution into~\eqref{eq:leaf-tv}, followed by $\sum_\tau\upsilon_{\mathcal X}(\mathcal X_\tau)\upsilon_{\mathcal Y}(\mathcal Y_\tau)=1$ and $\sum_\tau\upsilon_{\mathcal X}(\mathcal X_\tau)\le2^c$, gives
\begin{equation}\label{eq:leaf-tv-2}
 \TV(\pi_\lambda,\pi_\mu)\le\sum_\tau\upsilon_{\mathcal X}(\mathcal X_\tau)\upsilon_{\mathcal Y}(\mathcal Y_\tau)\,\E_{\upsilon_{\mathcal Z}}\mathsf u_\tau+\frac14+2^c\ee^{-\kappa t/16}.
\end{equation}

\paragraph{Step 4. Apply stability.}
Let $\nu_\tau=\mu_1(z\mid\mathbf a\in\mathcal X_\tau)$. Bayes' rule and the uniform input marginal of $\mu_1$ give $\nu_\tau(z)=\upsilon_{\mathcal Z}(z)\mu_1(\mathbf a\in\mathcal X_\tau\mid z)/\upsilon_{\mathcal X}(\mathcal X_\tau)$, so $\E_{\upsilon_{\mathcal Z}}\mathsf u_\tau=\TV(\upsilon_{\mathcal Z},\nu_\tau)$. Lemma~\ref{lem:stability} bounds this expectation by $1/24$ when $\upsilon_{\mathcal X}(\mathcal X_\tau)\ge\ee^{-t}$. The expectation is at most $1$ for the remaining leaves, and there are at most $2^c$ leaves. Consequently,
\[
 \sum_\tau\upsilon_{\mathcal X}(\mathcal X_\tau)\upsilon_{\mathcal Y}(\mathcal Y_\tau)\,\E_{\upsilon_{\mathcal Z}}\mathsf u_\tau
 \le\frac1{24}+\sum_{\tau:\,\upsilon_{\mathcal X}(\mathcal X_\tau)<\ee^{-t}}
 \upsilon_{\mathcal X}(\mathcal X_\tau)\upsilon_{\mathcal Y}(\mathcal Y_\tau)
 \le\frac1{24}+2^c\ee^{-t}.
\]
Using~\eqref{eq:leaf-tv-2}, $\kappa/16>0.007257$, $0.0095\ln2<0.006585$, $c\le0.0095t$, and $t\ge6000$, we obtain
\[
 \TV(\pi_\lambda,\pi_\mu)\le\tfrac1{24}+\tfrac14+2^c(\ee^{-\kappa t/16}+\ee^{-t})
 \le\tfrac1{24}+\tfrac14+\ee^{-0.00067t}+\ee^{-0.99t}<\tfrac8{25}.
\]
This bounds the acceptance gap for each fixing of the coins.
Averaging over the coins contradicts~\eqref{eq:acceptance-gap}.

For sufficiently large $n$, let $p$ be the largest odd prime with $n_p\le n$. By Lemma~\ref{lem:parameters}(4), each party can encode its input to $\F$ as a valid $n_p$-bit string, so $\Rint(\F_{n_p})\ge\Rint(\F)\ge0.0095t$. Lemma~\ref{lem:parameters}(6) gives $n_p=(1-o(1))n$ and $\Rint(\F_n)=\Rint(\F_{n_p})$. Since $t=\lfloor n_p^{1/2-\varepsilon}\rfloor$, it follows that $\Rint(\F_n)=\Omega_\varepsilon(n^{1/2-\varepsilon})$.
\end{proof}

\paragraph{Acceptance of a single query.}
For a legal planted query, both rational functions are invariant by construction.
For an independent input, invariance forces agreement at $p$ distinct points.

\begin{proof}[Proof of Lemma~\ref{lem:planting-real}]\hypertarget{proof:lem:planting-real}{}
The input $\mathbf a$ is uniform on $\mathcal X$. Given $\mathcal H,\mathbf B,\mathbf h$, the map $\mathbf a\mapsto\mathbf B\mathbf h-\mathbf a$ is a bijection on $\mathcal X$. Hence $\mathbf b$ is uniform and independent of $(\mathcal H,\mathbf B,\mathbf h)$, so the query is uniform on $\mathcal Z$.

For a legal query, $\mathbf B^{-1}(\mathbf a+\mathbf b)=\mathbf h$ is $\mathcal H$-invariant, and Lemma~\ref{lem:test-meaning} gives $\f=1$. The entries of $\mathbf B((0,1)^\top)$ are independent and uniform in $\Fq$. Thus
\[
 \mu_1[\f=0]=\Pr[\det\mathbf B=0]\le\Pr[\det\mathbf B((0,1)^\top)=0]=1-(1-q^{-2})(1-q^{-1})\le2/q.
\]

For the last bound, fix a legal query $z=(\mathcal H,\mathbf B,\mathbf b)$ and draw $\mathbf a$ uniformly. Away from its fixed point, $\mathcal H$ has $q/p$ orbits of size $p$. By Lemma~\ref{lem:parameters}(5), $q/p>2d$, whereas $\det\mathbf B$ has at most $2d$ zeros. Choose an orbit containing no zero of $\det\mathbf B$, take a nonzero representative $\mathbf u_0$ of one of its points, and set $\mathbf u_r=\mathbf G_{\mathcal H}^r\mathbf u_0$ for $0\le r<p$. For each $0\le r<p$, choose $W_r$ from $X,Y$ so that $W_r(\mathbf u_r)\ne0$. Write $\det(\mathbf v,\mathbf u)$ for the determinant with columns $\mathbf v,\mathbf u$. The degree-$2d$ form
\[
 \prod_{0\le r'<p,\ r'\ne r}\frac{\det(\bv,\mathbf u_{r'})}{\det(\mathbf u_r,\mathbf u_{r'})}
 \left(\frac{W_r}{W_r(\mathbf u_r)}\right)^{2d-p+1}
\]
takes value $1$ at $\mathbf u_r$ and $0$ at every other $\mathbf u_{r'}$. Thus evaluation on these representatives maps $\mathcal V_{2d}$ onto $\Fq^p$. The values of $\mathbf a+\mathbf b$ at the $p$ representatives are independent and uniform in $\Fq^2$, and multiplication by each invertible $\mathbf B(\mathbf u_r)^{-1}$ preserves this property. If $\f(\mathbf a;z)=1$, Lemma~\ref{lem:test-meaning} makes the resulting $p$ values equal. Their equality has probability $q^{-2(p-1)}$. Illegal queries always fail the test, so the same upper bound holds under $\lambda_1$.
\end{proof}

\Needspace{24\baselineskip}
\appendix
\section{One-Way Quantum Lower Bound}\label{sec:quantum-lower}

Montanaro~\cite[Appendix~A]{montanaro} analyzes a projection protocol
due to Raz~\cite{raz} to simulate a $b$-qubit one-way message with $O(2^{b/2})$
classical bits. For $\F_n$, Theorem~\ref{thm:classical-lower} thus
gives a lower bound on~$b$.

\begin{theorem}\label{thm:quantum-lower}
For every sufficiently large $n$,
$\Qow(\F_n)\ge (1-2\varepsilon)\log n-O_\varepsilon(1)$.
\end{theorem}

We prove Theorem~\hyperlink{proof:thm:quantum-lower}{\ref*{thm:quantum-lower}}
after stating the simulation bound for mixed messages and public coins.

\begin{lemma}[Montanaro's simulation]\label{lem:quantum-to-classical}
Every Boolean function $\F$ satisfies
$\mathsf R^\to_{1/3}(\F)=O\bigl(2^{\Qow(\F)/2}\bigr)$.
\end{lemma}

For completeness, we prove Lemma~\hyperlink{proof:lem:quantum-to-classical}{\ref*{lem:quantum-to-classical}}
below, after stating the bound for the projection test.

\begin{proof}[Proof of Theorem~\ref{thm:quantum-lower}]\hypertarget{proof:thm:quantum-lower}{}
Let $b=\Qow(\F_n)$. Since an interactive protocol can use just one
message, Theorem~\ref{thm:classical-lower} and
Lemma~\ref{lem:quantum-to-classical} give, for some $c_\varepsilon>0$
and all sufficiently large $n$,
\[
 c_\varepsilon n^{1/2-\varepsilon}\le\Rint(\F_n)
 \le\mathsf R^\to_{1/3}(\F_n)=O(2^{b/2}).
\]
Taking logarithms yields $b\ge(1-2\varepsilon)\log n-O_\varepsilon(1)$.
\end{proof}

\paragraph{Reduction to Raz's projection protocol.}\label{sec:montanaro}
Once we fix the public coins and sample a pure state from Alice's
mixture, Bob's acceptance probability may be arbitrarily close to $1/2$.
We compare it with a random threshold instead. Only a small fraction
of thresholds lie close to this probability.
Fix $0<\gamma<1/2$ and an even integer $s\ge2$. Alice holds a unit vector
$|\psi\rangle\in\mathbb C^s$, and Bob holds an orthogonal projector $\mathbf M$
of rank $s/2$. Write $\beta=\langle\psi|\mathbf M|\psi\rangle$.
Given the promise $|\beta-1/2|\ge\gamma$, Bob must decide whether $\beta>1/2$.

\begin{lemma}\label{lem:montanaro}
This problem admits a public-coin one-way protocol using $O_\gamma(\sqrt s)$ bits
with error at most $1/64$.
\end{lemma}

At the end of this section we prove
Lemma~\hyperlink{proof:lem:montanaro}{\ref*{lem:montanaro}} by adapting the analysis of Montanaro~\cite[Appendix~A]{montanaro} to an
arbitrary fixed gap $\gamma$ and finitely many public bits.

\begin{proof}[Proof of Lemma~\ref{lem:quantum-to-classical}]\hypertarget{proof:lem:quantum-to-classical}{}
Fix a protocol of cost $b=\Qow(\F)$ qubits. Taking the direct sum over message
lengths gives a message space $\mathbb C^s$ with $s\le\sum_{j=0}^b2^j<2^{b+1}$.
Fix an outcome $\rho$ of the public coins. On inputs $x,y$, let $\bPsi_x$
be Alice's density matrix on $\mathbb C^s$ and let $\mathbf E_y$ be Bob's
acceptance operator. Both operators can depend on $\rho$. Write
$0\le\mathbf E_y\le\mathbf I$ to mean that $\mathbf E_y$ and
$\mathbf I-\mathbf E_y$ are positive semidefinite. With $\Tr$ denoting
the trace, the acceptance probability is $\Tr(\mathbf E_y\bPsi_x)$.

\begin{enumerate}
\item Alice samples a unit eigenvector $|\psi\rangle$ of $\bPsi_x$ from a
spectral decomposition, with probability equal to its eigenvalue. Independently
of Alice's sample, the parties use public coins to draw $\theta$ uniformly from
$\{j/32:j\in[32]\}$.
\item Alice uses $|\psi,0\rangle=|\psi\rangle\oplus\mathbf 0$ in
$\mathbb C^s\oplus\mathbb C^s$. Bob sets
$\mathbf A=(\mathbf E_y+(1-\theta)\mathbf I)/2$. Since $0\le\mathbf A\le\mathbf I$,
the product $\mathbf A(\mathbf I-\mathbf A)$ is positive semidefinite.
Bob uses its positive semidefinite square root to form
\[
 \mathbf M=
 \begin{pmatrix}
 \mathbf A&\sqrt{\mathbf A(\mathbf I-\mathbf A)}\\
 \sqrt{\mathbf A(\mathbf I-\mathbf A)}&\mathbf I-\mathbf A
 \end{pmatrix}.
\]
\item They run the protocol of Lemma~\ref{lem:montanaro} on $(|\psi,0\rangle,\mathbf M)$ in dimension $2s$ with
fresh public coins, and $\gamma=1/256$. Bob returns its output.
\end{enumerate}

The blocks commute, so $\mathbf M^2=\mathbf M$ and
$\rank\mathbf M=\Tr\mathbf M=s$. Writing
$\beta=\langle\psi|\mathbf E_y|\psi\rangle$, we have
\[
 \langle\psi,0|\mathbf M|\psi,0\rangle-\tfrac12=(\beta-\theta)/2.
\]
For fixed $x,y,\rho,\psi$, at most one threshold satisfies
$|\beta-\theta|<1/128$. At all other thresholds, Lemma~\ref{lem:montanaro}
gives $\mathbf 1\{\theta<\beta\}$ with error at most $1/64$.
Also $|\Pr_\theta[\theta<\beta]-\beta|\le1/32$. Hence
\[
 \bigl|\Pr[\text{Bob outputs }1\mid x,y,\rho,\psi]-\beta\bigr|
 \le 1/64+1/32+1/32=5/64.
\]
Since $\E[\beta\mid x,y,\rho]=\Tr(\mathbf E_y\bPsi_x)$, averaging over
$|\psi\rangle$ and $\rho$ bounds the error by $1/3+5/64<1/2$.
A majority vote over a constant number of independent runs reduces the error
to $1/4$ at a total cost of $O(\sqrt{2s})=O(2^{b/2})$ bits. Since the input sets are finite, fixing all coins yields only finitely many
distinct deterministic protocols. Approximating their probabilities by
dyadic weights within total variation $1/12$ gives error at most $1/3$
using finitely many public bits.
\end{proof}

\paragraph{Raz's protocol and Montanaro's analysis.}
Alice sends the index of the public random vector with the largest
overlap with $|\psi\rangle$. Bob tests the length of its projection
under $\mathbf M$.

\begin{proof}[Proof of Lemma~\ref{lem:montanaro}]\hypertarget{proof:lem:montanaro}{}
We may assume that $s$ is sufficiently large in terms
of $\gamma$ by padding $|\psi\rangle$ with zeros and extending $\mathbf M$ by a
projector of half the added dimension. This preserves $\beta$ and keeps
the dimension $O_\gamma(s)$. Fix a constant $a_\gamma>0$ to be chosen below.

\begin{enumerate}
\item Using public coins, the parties sample $2^{\lceil a_\gamma\sqrt s\rceil}$
independent Haar-random unit vectors in $\mathbb C^s$.
\item Alice sends the index of a vector $|\phi\rangle$ maximizing
$|\langle\psi|\phi\rangle|$.
\item Bob outputs $\mathbf 1\{\langle\phi|\mathbf M|\phi\rangle>1/2\}$.
\end{enumerate}

Let $r=|\langle\psi|\phi\rangle|$. For a Haar-random unit vector $|\xi\rangle$,
$\Pr[|\langle\psi|\xi\rangle|^2\ge u]=(1-u)^{s-1}$ for $0\le u\le1$.
For any fixed $c_\gamma>0$, choosing $a_\gamma$ sufficiently large gives
\[
 \Pr[r<c_\gamma s^{-1/4}]
 \le \exp\!\left(-2^{\lceil a_\gamma\sqrt s\rceil}
       (1-c_\gamma^2/\sqrt s)^{s-1}\right)\le 1/128.
\]
Choose the global phase of $|\phi\rangle$ so that
$\langle\psi|\phi\rangle=r$. Almost surely $r<1$, and
$|\psi^\perp\rangle=(|\phi\rangle-r|\psi\rangle)/\sqrt{1-r^2}$ is a unit
vector orthogonal to $|\psi\rangle$. Given $r$, this vector is Haar-random in the orthogonal
complement of $|\psi\rangle$ by unitary invariance. Suppose $\beta\le1/2-\gamma$.
Then
\[
 \langle\phi|\mathbf M|\phi\rangle-\tfrac12
 \le -\gamma r^2
 +2r\sqrt{1-r^2}\operatorname{Re}\langle\psi^\perp|\mathbf M|\psi\rangle
 +(1-r^2)(\langle\psi^\perp|\mathbf M|\psi^\perp\rangle-\tfrac12).
\]
Condition on $r\ge c_\gamma s^{-1/4}$. The probability that the cross term
exceeds $\gamma r^2/2$ is at most $\exp(-\Omega(\gamma^2sr^2))$ by the
same overlap formula in dimension $s-1$, since $\|\mathbf M|\psi\rangle\|\le1$.
The compression of $\mathbf M$ to the orthogonal complement of $|\psi\rangle$
is a positive contraction of rank at most $s/2$. It is bounded above by
the projector onto its range. For a rank-$j$ projector
and a Haar-random unit vector in dimension $s-1$, the probability that the
squared projection length exceeds $(1+u)j/(s-1)$ is at most
$\exp(-ju^2/3)$ for $0\le u\le1$ by Montanaro~\cite[Lemma~13]{montanaro}.
Enlarging the range to dimension $s/2$ and taking $u=\gamma r^2/2$ gives
\[
 (1+u)\frac{s}{2(s-1)}\le\tfrac12+\gamma r^2/2,\qquad
 \Pr[\langle\psi^\perp|\mathbf M|\psi^\perp\rangle>\tfrac12+\gamma r^2/2\mid r]
 \le\exp(-\Omega(\gamma^2sr^4)).
\]
Since $sr^4\ge c_\gamma^4$, choose $c_\gamma$ so the two tail bounds sum
to at most $1/128$. For $\beta\ge1/2+\gamma$, apply the same argument to
$\mathbf I-\mathbf M$ (ties have probability zero). Including the probability
of a small overlap gives error at most $1/64$. Alice sends
$\lceil a_\gamma\sqrt s\rceil$ bits.

Finitely many public bits suffice. By compactness, each party can round
its input to a fixed finite $(\gamma/8)$-net in its input space, using the
Euclidean norm for vectors and the operator norm for projectors. This changes $\beta$ by at most
$2(\gamma/8)+\gamma/8<\gamma/2$. Run the protocol with gap $\gamma/2$
and choose the constants above for error at most $1/128$. On these finite
nets, fixing the coins gives only finitely many distinct deterministic
protocols. Approximating their probabilities by dyadic weights within
total variation $1/128$ gives error at most $1/64$ at the same cost.
\end{proof}

Appendix~\ref{sec:classical-upper} matches the classical lower bound with an $O(t)$-bit protocol.

\section{Classical Communication Upper Bound}\label{sec:classical-upper}

Bob describes the group indices along the walk, and Alice sends one
randomly chosen table entry. The parties can then reduce all $t$
queries to one instance of sparse set disjointness.

\begin{theorem}\label{thm:classical-upper-concrete}
For all sufficiently large $n$, $\Rint(\F_n)=O_\varepsilon(n^{1/2-\varepsilon})$.
\end{theorem}

We prove Theorem~\hyperlink{proof:thm:classical-upper-concrete}{\ref*{thm:classical-upper-concrete}}
after the next lemma, which bounds the cost of the reduction.

In $\DISJ^t(\mathcal U)$, each party holds a subset of a finite set
$\mathcal U$. Each subset has at most $t$ elements. Bob must output $1$
if the subsets are disjoint and $0$ otherwise.

The reduction works for any symmetry test $\f$ with parameters $(p,\rho)$, group index set
$\mathcal I$, and table alphabet $\mathcal A$. Let $\F$ be its length-$t$
list function from Definition~\ref{def:list}.

\begin{lemma}\label{lem:classical-upper}
If $t\rho\le1/5$, then
$
 \Rint(\F)\le 3t+2\lceil\log|\mathcal I|\rceil+\lceil\log|\mathcal A|\rceil
 +\mathsf R_{1/12}\bigl(\DISJ^t([t]\times\mathcal A)\bigr).
$
\end{lemma}

We prove Lemma~\hyperlink{proof:lem:classical-upper}{\ref*{lem:classical-upper}} at the end of this section.

\begin{proof}[Proof of Theorem~\ref{thm:classical-upper-concrete}]\hypertarget{proof:thm:classical-upper-concrete}{}
Choose $p$ as in Definition~\ref{def:F} and recall that $t=\lfloor n_p^{1/2-\varepsilon}\rfloor$.
By Lemmas~\ref{lem:symmetry-real} and~\ref{lem:parameters}(3),
$t\rho=8td/(q+1)=o(1)$. For error $1/12$,
Braverman, Garg, Pankratov, and Weinstein~\cite[Theorem~9.8]{bgpw}
give a public-coin protocol for $\DISJ^t(\mathcal U)$ using at most
$(2/\ln 2)t+o(t)$ bits when $t\to\infty$ and $|\mathcal U|/t\to\infty$.
Here $\mathcal U=[t]\times\Fq^2$, so $|\mathcal U|/t=q^2\to\infty$.

Each party sends one bit indicating whether its encoding is legal.
Bob outputs $0$ if either bit is zero. Otherwise they run the protocol of
Lemma~\ref{lem:classical-upper} on the decoded inputs. Since
$|\mathcal I|<q^2$ and $\log q=O_\varepsilon(\log n_p)=o(t)$,
\[
 \Rint(\F_{n_p})\le (3+2/\ln2)t+O(\log q)+o(t)=O(t).
\]
Lemma~\ref{lem:parameters}(6) gives $\Rint(\F_n)=\Rint(\F_{n_p})$,
and $t\le n^{1/2-\varepsilon}$.
\end{proof}

\paragraph{Reduction to sparse set disjointness.}\label{sec:classical-protocol}
Alice needs the group index of each query to compute her set.
Bob can convey all these indices by describing the walk modulo
$|\mathcal I|$.

\begin{proof}[Proof of Lemma~\ref{lem:classical-upper}]\hypertarget{proof:lem:classical-upper}{}
Alice has $x\in\mathcal X$ and Bob has the walk
$y=(\mathbf s_1;c_1,\ldots,c_{t-1})\in\mathcal Y$.
Write $z_l(y)=(i_l,j_l)$ for $l\in[t]$ and
$\mathcal J_y=\{l\in[t]:z_l(y)\in\mathcal Z_\leg\}$.

\begin{enumerate}
\item Bob sends both coordinates of $\mathbf s_1$ modulo $|\mathcal I|$
and the three-bit label of each successive edge. The walk maps are affine
over the integers and $|\mathcal I|$ divides $m$. Thus Alice can compute
$\mathbf s_l$ modulo $|\mathcal I|$ and recover the index of $i_l$ as
$\mathbf s_l(1)\bmod|\mathcal I|$ for all $l\in[t]$.
\item Using public coins, the parties sample $u$ uniformly from $\mathcal P$.
Alice sends $\mathsf e_x(u)$. For each $l\in\mathcal J_y$, Bob computes $\alpha_l$ from
\[
 (g_{i_l}\cdot u,\alpha_l)
 =\mathsf{act}_{z_l(y)}(g_{i_l},u,\mathsf e_x(u)),
\]
where $g_{i_l}$ is the fixed generator of $\mathcal H_{i_l}$.
\item Alice forms $\mathcal U_A$ and Bob forms $\mathcal U_B$ in $[t]\times\mathcal A$,
\[
 \mathcal U_A=\{(l,\mathsf e_x(g_{i_l}\cdot u)):l\in[t]\},\qquad
 \mathcal U_B=\{(l,\alpha_l):l\in\mathcal J_y\}.
\]
They run a sparse set disjointness protocol with error at most $1/12$
using fresh randomness. Bob returns the complement of its output.
\end{enumerate}

For $l\in\mathcal J_y$, Definition~\ref{def:symmetry} gives
\[
 (l,\alpha_l)\in\mathcal U_A
 \iff \alpha_l=\mathsf e_x(g_{i_l}\cdot u)
 \iff u\in\mathcal M_{x,z_l(y),g_{i_l}}.
\]
If $\F(x;y)=1$, some $l\in\mathcal J_y$ satisfies $\f(x;z_l(y))=1$.
Hence $\Pr[\mathcal U_A\cap\mathcal U_B=\varnothing]\le\rho$.
If $\F(x;y)=0$, all legal queries fail and each $g_{i_l}$ is nonidentity, so
\[
 \Pr[\mathcal U_A\cap\mathcal U_B\ne\varnothing]
 \le\sum_{l\in\mathcal J_y}
 \frac{|\mathcal M_{x,z_l(y),g_{i_l}}|}{|\mathcal P|}\le t\rho.
\]
The total error is at most $t\rho+1/12<1/3$.
The first two steps use $2\lceil\log|\mathcal I|\rceil+3(t-1)+\lceil\log|\mathcal A|\rceil$
bits, and each set in the last step has size at most $t$.
\end{proof}

Appendix~\ref{sec:stability} proves the stability estimate used in
the classical lower bound.

\section{Stability of the Planted Query}\label{sec:stability}

We prove Lemma~\ref{lem:stability}. The planted query remains nearly
uniform even after restricting Alice's input to a set of density at
least $\ee^{-t}$. Section~\ref{sec:stability-proof} reduces the proof
to sets with fixed polynomial remainders. For each such set,
Section~\ref{sec:one-set} treats the local values of the query and
the remaining coefficients separately.

\subsection{Reduction to Fixed Remainders}\label{sec:stability-proof}

Recall that $\mathcal X=\mathcal V_{2d}^2$. Given $\mathbf a_0\in\mathcal X$
and a nonzero form $s\in\mathcal V_r$ with $0\le r\le2d+1$, put
\[
 \mathcal X_{s,\mathbf a_0}=\mathbf a_0+s\mathcal V_{2d-r}^2,
 \qquad \mathcal V_{-1}=\{0\}.
\]
Membership in $\mathcal X_{s,\mathbf a_0}$ fixes both forms modulo $s$.
For a nonempty $\mathcal S_0\subseteq\mathcal X_{s,\mathbf a_0}$, write
$\theta=|\mathcal S_0|/|\mathcal X_{s,\mathbf a_0}|$ and let $\omega_0$
be the law of $\mathbf a_1=(\mathbf a-\mathbf a_0)/s$ for uniform
$\mathbf a\in\mathcal S_0$. Multiplication by $s$ is injective, so
$\mathbf a_1$ is uniform on a set of density $\theta$ in $\mathcal V_{2d-r}^2$.

Fix $0<\delta_0<1/2$, set $\gamma_0=2$ and let
$j_0=\lceil(2t+1)/\ln q\rceil$. For $r\le2pt/\ln 2$, Lemma~\ref{lem:parameters}(3)
gives $pr+pj_0=O(p^2t)=o(d)$. We impose the following bound on the
probability of any further remainder. For every
$1\le j\le pj_0$, nonzero $s'\in\mathcal V_j$ and
$\mathbf c\in\mathcal V_{2d-r}^2$, require
\begin{equation}\label{eq:global-source}
 \omega_0\bigl[\mathbf a_1\in\mathbf c+s'\mathcal V_{2d-r-j}^2\bigr]
 \le\gamma_0^{\lceil j/p\rceil}q^{-2j}.
\end{equation}

\begin{lemma}\label{lem:one-set}
If $r\le2pt/\ln2$, $\theta\ge\ee^{-2t}$ and~\eqref{eq:global-source}
holds, then
\[
 \TV\bigl(\mu_1(z\mid\mathbf a\in\mathcal S_0),\upsilon_{\mathcal Z}\bigr)
 \le 5\delta_0+o(1)
\]
uniformly over all such $\mathcal S_0,s,\mathbf a_0$ for fixed $\delta_0$.
\end{lemma}

We prove Lemma~\ref{lem:one-set} in Section~\hyperlink{proof:lem:one-set}{\ref*{sec:one-set}}.

\begin{proof}[Proof of Lemma~\ref{lem:stability}]\hypertarget{proof:lem:stability}{}
Fix $\mathcal S\subseteq\mathcal X$ of density at least $\ee^{-t}$.
We partition all but a $\delta_0$ fraction of $\mathcal S$ by repeatedly
choosing the remainder that maximizes a weighted density.

Start with $\mathcal S'=\mathcal S$. While $|\mathcal S'|\ge\delta_0|\mathcal S|$,
choose $s,\mathbf a_0$ as above to maximize
\[
 \gamma_0^{-\lceil r/p\rceil}
 \upsilon_{\mathcal X}(\mathcal S'\mid\mathcal X_{s,\mathbf a_0}),
 \qquad r=\deg s.
\]
Set $\mathcal S_0=\mathcal S'\cap\mathcal X_{s,\mathbf a_0}$. Comparing
with $s=1$ gives, for sufficiently large $p$,
\[
 \theta\gamma_0^{-\lceil r/p\rceil}
 \ge\upsilon_{\mathcal X}(\mathcal S')\ge\delta_0\ee^{-t}\ge\ee^{-2t}.
\]
Thus $\theta\ge\ee^{-2t}$ and $r\le2pt/\ln2$. Fixing the additional
remainder in~\eqref{eq:global-source} restricts $\mathbf a$ to
$\mathcal X_{ss',\mathbf a_0+s\mathbf c}$, a fraction $q^{-2j}$ of
$\mathcal X_{s,\mathbf a_0}$ by the dimension formula for homogeneous forms.
Maximality gives
\[
 \omega_0\bigl[\mathbf a_1\in\mathbf c+s'\mathcal V_{2d-r-j}^2\bigr]
 =q^{-2j}\frac{\upsilon_{\mathcal X}(\mathcal S'\mid\mathcal X_{ss',\mathbf a_0+s\mathbf c})}{\theta}
 \le q^{-2j}\gamma_0^{\lceil(r+j)/p\rceil-\lceil r/p\rceil}
 \le q^{-2j}\gamma_0^{\lceil j/p\rceil}.
\]
Remove $\mathcal S_0$ from $\mathcal S'$ and repeat. Each step removes a
nonempty set. Since $\mathbf a$ is uniform under $\mu_1$, convexity and
Lemma~\ref{lem:one-set} give
\[
 \TV\bigl(\mu_1(z\mid\mathbf a\in\mathcal S),\upsilon_{\mathcal Z}\bigr)
 \le\delta_0+\sum_{\mathcal S_0}\frac{|\mathcal S_0|}{|\mathcal S|}
  \TV\bigl(\mu_1(z\mid\mathbf a\in\mathcal S_0),\upsilon_{\mathcal Z}\bigr)
 \le6\delta_0+o(1).
\]
The bound is uniform in $\mathcal S$. Letting $p\to\infty$ and then
$\delta_0\to0$ proves the claim.
\end{proof}

To prove Lemma~\ref{lem:one-set}, we must track the remainder modulo
$s$ under the action of $\mathcal H$. We do so by recording local
values at the zeros of $s$.

\subsection{Local Values Along Subgroup Orbits}\label{sec:local-values}

Let $\overline{\mathbb F}_q$ be an algebraic closure of $\Fq$. Extend the
notation $[x:y]$ and the matrix action from Section~\ref{sec:forms} to
nonzero vectors over $\overline{\mathbb F}_q$. These classes are the
geometric points, and those with a representative in $\Fq^2$ form
$\mathbb P^1(\Fq)$. Frobenius sends $[x:y]$ to $[x^q:y^q]$. A closed point
is a Frobenius orbit, and its degree is the orbit size.

An effective divisor $\mathcal L$ assigns a multiplicity
$\mathcal L(v)\in\mathbb Z_{\ge0}$ to each closed point $v$, positive at
only finitely many points. Its support $\supp\mathcal L$ is the set of
points of positive multiplicity, and its geometric support is the
union of their orbits. For a geometric point $v$, $\mathcal L(v)$ is
the multiplicity of its orbit. Then $\deg\mathcal L=\sum_{v\in\supp\mathcal L}
\mathcal L(v)\deg v$.

A finite closed point of degree $e$ consists of the roots of a monic irreducible polynomial $\varphi\in\Fq[T]$ of degree $e$ and has homogeneous equation $Y^e\varphi(X/Y)=0$. The point $[1:0]$ has degree one and equation $Y=0$. For an effective divisor $\mathcal L$, choose $s_{\mathcal L}$ to be a
nonzero scalar multiple of the product of these forms raised to their
multiplicities in $\mathcal L$. For the empty divisor, take
$s_{\mathcal L}=1$.

For $s\in\mathcal V_j$, a finite closed point with polynomial $\varphi$, and multiplicity $c\ge1$, use $T=X/Y$ and write uniquely
\[
 s(T,1)\equiv\sum_{i=1}^c s_i(T)\varphi(T)^{i-1}\pmod{\varphi(T)^c},
 \qquad \deg s_i<\deg\varphi.
\]
Layer $i$ consists of the $\deg\varphi$ coefficients of $s_i$. At
infinity use $T=Y/X$ and take the coefficient of $T^{i-1}$ in $s(1,T)$.
A prefix reads initial layers at each point, and its degree is the sum
of the numbers of layers weighted by the point degrees.

For $v\in\supp\mathcal L$, let $\varphi_v$ be its defining monic
irreducible polynomial in the finite chart and put $\varphi_v=T$ at
infinity. The local value space is the product ring
\[
 \mathcal R_{\mathcal L}
 =\prod_{v\in\supp\mathcal L}\Fq[T]/(\varphi_v^{\mathcal L(v)}).
\]
The value $s|_{\mathcal L}\in\mathcal R_{\mathcal L}$ consists of the
residue classes of $s(T,1)$ at finite points and of $s(1,T)$ at infinity.
It extends entrywise to vectors and matrices. For $\mathcal L$ empty,
there is a single local value. If $\mathcal L\le\mathcal L'$ pointwise,
$\mathbf k|_{\mathcal L}$ for $\mathbf k\in\mathcal R_{\mathcal L'}^2$
reduces each component modulo $\varphi_v^{\mathcal L(v)}$ at each
$v\in\supp\mathcal L$.

Fixing local values fixes a remainder. The next lemma also identifies
which values remain free when we specify additional layers.
\begin{lemma}\label{lem:local-values}
Let $\mathcal L$ be an effective divisor of degree $r\le j+1$. The restriction $\mathcal V_j\to\mathcal R_{\mathcal L}$ is surjective, $\dim_{\Fq}\mathcal R_{\mathcal L}=r$, and its kernel is $s_{\mathcal L}\mathcal V_{j-r}$, where negative-degree spaces are zero. For $\mathbf a_0\in\mathcal V_j^2$ and uniform $\mathbf a\in\mathcal V_j^2$, every $\mathbf k\in\mathcal R_{\mathcal L}^2$ has probability $\Pr[\mathbf a|_{\mathcal L}=\mathbf k]=q^{-2r}$, and
\[
 \{\mathbf a:\mathbf a|_{\mathcal L}=\mathbf a_0|_{\mathcal L}\}=\mathbf a_0+s_{\mathcal L}\mathcal V_{j-r}^2,
\]
with a unique representation on the right. For an effective divisor $\mathcal L'$ with $r+\deg\mathcal L'\le j+1$, the rule
\[
 \mathbf a_1|_{\mathcal L'}\longmapsto
 (\mathbf a_0+s_{\mathcal L}\mathbf a_1)|_{\mathcal L+\mathcal L'},
 \qquad \mathbf a_1\in\mathcal V_{j-r}^2,
\]
defines an affine bijection from $\mathcal R_{\mathcal L'}^2$ to $\{\mathbf k\in\mathcal R_{\mathcal L+\mathcal L'}^2:\mathbf k|_{\mathcal L}=\mathbf a_0|_{\mathcal L}\}$.
\end{lemma}

See Section~\hyperlink{proof:lem:local-values}{\ref*{sec:algebra-proofs}} for the proof.

\paragraph{Invariant forms.}
Fix $\mathcal H=(u_{\mathcal H},\sigma)\in\mathcal I$ and write
$\mathbf S=\mathbf S_{u_{\mathcal H}}$. In the coordinates
$(U,V)^\top=\mathbf S^{-1}\bv$, the generator sends $U$ to $U+\sigma V$
and fixes $V$. Put $h_{\mathcal H}=U^p-\sigma^{p-1}UV^{p-1}$ and let
$\mathcal V_j^{\mathcal H}$ be the $\mathcal H$-invariant forms in
$\mathcal V_j$. For $(u,v)^\top=\mathbf S^{-1}(x,y)^\top$, define
$\mathsf P_{\mathcal H}([x:y])=[h_{\mathcal H}(u,v):v^p]$ with target a
second projective line, called the quotient line. At a point in the
fiber over $[a:b]$, the fiber multiplicity is the multiplicity of the
linear factor vanishing at that point in $b h_{\mathcal H}-aV^p$.
For an effective divisor $\mathcal D$ on the quotient line,
$\mathsf P_{\mathcal H}^*\mathcal D$ assigns each point the product of its
fiber multiplicity and the multiplicity of its image in $\mathcal D$.

Invariant forms take their values from the quotient line. We need
the substitution that produces these forms and its effect on local values.
\begin{lemma}\label{lem:quotient-data}
For $p\mid j$,
\begin{equation}\label{eq:invariant-forms}
 \mathcal V_j^{\mathcal H}=\{s(h_{\mathcal H},V^p):s\in\mathcal V_{j/p}\},\qquad \dim\mathcal V_j^{\mathcal H}=j/p+1 .
\end{equation}
The map $\mathsf P_{\mathcal H}$ is well defined and commutes with Frobenius. Each finite fiber in the $(U,V)$ chart is an $\mathcal H$-orbit of $p$ points of multiplicity one. The fiber at infinity is $u_{\mathcal H}$ with multiplicity $p$. For every effective divisor $\mathcal D$ on the quotient line,
\begin{equation}\label{eq:pullback-degree}
 \deg(\mathsf P_{\mathcal H}^*\mathcal D)=p\deg\mathcal D .
\end{equation}
If the geometric support of $\mathcal L$ avoids $u_{\mathcal H}$ and
meets each fiber at most once, its image divisor $\mathcal D$ has the
same degree. For $p\mid j$ and $\deg\mathcal D\le j/p+1$, the map
$s|_{\mathcal D}\mapsto s(h_{\mathcal H},V^p)|_{\mathcal L}$ with
$s\in\mathcal V_{j/p}$ is an $\Fq$-linear isomorphism
$\mathcal R_{\mathcal D}\to\mathcal R_{\mathcal L}$. For any effective
divisor $\mathcal D$ on the quotient line and $s,s'\in\mathcal V_{j/p}$
with $p\mid j$, equality $s|_{\mathcal D}=s'|_{\mathcal D}$ implies
$s(h_{\mathcal H},V^p)|_{\mathsf P_{\mathcal H}^*\mathcal D}
=s'(h_{\mathcal H},V^p)|_{\mathsf P_{\mathcal H}^*\mathcal D}$.
\end{lemma}

See Section~\hyperlink{proof:lem:quotient-data}{\ref*{sec:algebra-proofs}} for the proof.

\paragraph{The additional points in each orbit.}
Fix an effective divisor $\mathcal L$ of degree $r$ with geometric
support $\mathcal U$. To apply Lemma~\ref{lem:quotient-data}, exclude
$\mathcal H\in\mathcal I$ if $u_{\mathcal H}\in\mathcal U$ or if two
distinct points of $\mathcal U$ lie in the same $\mathcal H$-orbit.

For a geometric point $v$, write $[v]$ for the divisor with
multiplicity one at $v$ in a sum over geometric points, and write
$\mathcal Hv=\{\mathbf Gv:\mathbf G\in\mathcal H\}$ for its orbit. Put
$(\mathbf G\mathcal L)(v)=\mathcal L(\mathbf G^{-1}v)$. For each nonexcluded
$\mathcal H$, set
\[
 \mathcal D_{\mathcal H}=\sum_{u'\in\mathcal U}\mathcal L(u')\,[\mathsf P_{\mathcal H}(u')],\quad
 \mathcal L_{\mathcal H}=\sum_{\mathbf G\in\mathcal H}\mathbf G\mathcal L,\quad
 \mathcal N_{\mathcal H}=\mathcal L_{\mathcal H}-\mathcal L.
\]
The identity belongs to $\mathcal H$, so $\mathcal N_{\mathcal H}$ is
effective. For excluded $\mathcal H$, set it to the empty divisor.

We bound the probability of exclusion and, for each closed point $v$,
the probability that $v\in\supp\mathcal N_{\mathcal H}$.

\begin{lemma}[Subgroup orbits]\label{lem:orbit-data}
Let $\mathcal H$ be uniform on $\mathcal I$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em,itemsep=2pt]
\item For any distinct geometric points $u_1,u_2$,
\begin{equation}\label{eq:coverage}
 \Pr_{\mathcal H}[u_2\in\mathcal Hu_1]\le\frac{p-1}{q-1},
 \qquad
 \Pr_{\mathcal H}[\mathcal Hu_1=\{u_1\}]\le\frac1{q+1}.
\end{equation}
\item The probability of exclusion satisfies
\begin{equation}\label{eq:excluded}
 \Pr_{\mathcal H}[\mathcal H\text{ is excluded}]
 \le\frac r{q+1}+\frac{r(r-1)(p-1)}{q-1}.
\end{equation}
\item For every nonexcluded $\mathcal H$, the divisor
$\mathcal D_{\mathcal H}$ is defined over $\Fq$ and has degree $r$. Moreover,
\begin{equation}\label{eq:orbit-divisor}
 \mathsf P_{\mathcal H}^*\mathcal D_{\mathcal H}=\mathcal L_{\mathcal H},\qquad
 \deg\mathcal N_{\mathcal H}=(p-1)r .
\end{equation}
\item For any fixed closed point $v$,
\begin{equation}\label{eq:new-coverage}
 \Pr_{\mathcal H}[v\in\supp\mathcal N_{\mathcal H}]
 \le\frac{r(p-1)}{q-1}.
\end{equation}
\end{enumerate}
\end{lemma}

See Section~\hyperlink{proof:lem:orbit-data}{\ref*{sec:algebra-proofs}} for the proof.

The planted equation $\mathbf a+\mathbf b=\mathbf B\mathbf h$ links
the values of $\mathbf b$ on $\mathcal N_{\mathcal H}$ to Alice's
input. We next isolate those values in the query.

\subsection{The Query Distribution for Fixed Remainders}\label{sec:one-set}

Fix $\mathcal S_0,s,\mathbf a_0$ as in Lemma~\ref{lem:one-set}.
Factor $s$ over $\Fq$ and take $\mathcal L$ to be its zero divisor, including
the multiplicity at infinity. Thus $\deg\mathcal L=r$ and we may take
$s_{\mathcal L}=s$. By Lemma~\ref{lem:local-values},
$\mathcal X_{s,\mathbf a_0}=\{\mathbf a:\mathbf a|_{\mathcal L}
=\mathbf a_0|_{\mathcal L}\}$. The same lemma turns~\eqref{eq:global-source}
into the bound
\begin{equation}\label{eq:local-source}
 \omega_0[\mathbf a_1|_{\mathcal D}=\mathbf v]\le
 \gamma_0^{\lceil j/p\rceil}q^{-2j}
 \qquad (j=\deg\mathcal D\le pj_0,\ \mathbf v\in\mathcal R_{\mathcal D}^2).
\end{equation}
Indeed, the restriction is onto and its kernel consists of multiples
of $s_{\mathcal D}$.

\paragraph{Two estimates for the query.}
We first estimate the distribution of the local values of $\mathbf a_1$
on $\mathcal N_{\mathcal H}$, then the distribution of the remaining
query coefficients given those values. Draw $\mathcal H$ uniformly
from $\mathcal I$.

For a nonexcluded $\mathcal H$, \eqref{eq:orbit-divisor} gives
$\deg\mathcal N_{\mathcal H}=(p-1)r\le 2d-r+1$. Lemma~\ref{lem:local-values}
gives a linear map $\mathsf l:\mathcal R_{\mathcal N_{\mathcal H}}^2
\to\mathcal V_{2d-r}^2$ with $\mathsf l(\mathbf z)|_{\mathcal N_{\mathcal H}}=\mathbf z$.
Choose
\[
 s_{\mathcal L_{\mathcal H}}(\bv)
 =\prod_{\mathbf G\in\mathcal H}s_{\mathcal L}(\mathbf G^{-1}\bv),
 \qquad s_{\mathcal N_{\mathcal H}}=s_{\mathcal L_{\mathcal H}}/s_{\mathcal L}.
\]
The group permutes the factors, so $s_{\mathcal L_{\mathcal H}}$ is
invariant and has zero divisor $\mathcal L_{\mathcal H}$. Write
\[
 \mathbf z=\mathbf a_1|_{\mathcal N_{\mathcal H}},
 \qquad \mathbf a_2=\frac{\mathbf a_1-\mathsf l(\mathbf z)}{s_{\mathcal N_{\mathcal H}}}
 \in\mathcal V_{2d-pr}^2.
\]
Let $\pi_{\mathcal H}$ be the law of $\mathbf z$ under $\omega_0$. For
each $\mathbf z\in\mathcal R_{\mathcal N_{\mathcal H}}^2$, set
\[
 \mathcal S_{\mathbf z}
 =\{\mathbf a_2\in\mathcal V_{2d-pr}^2:
  \mathsf l(\mathbf z)+s_{\mathcal N_{\mathcal H}}\mathbf a_2\in\supp\omega_0\}.
\]
The inverse $\mathbf a_1=\mathsf l(\mathbf z)+s_{\mathcal N_{\mathcal H}}\mathbf a_2$
makes $\mathbf a_2$ uniform on $\mathcal S_{\mathbf z}$ conditional on
any $\mathbf z$ of positive probability.
For excluded $\mathcal H$, take $\pi_{\mathcal H}$ to be the point mass on the empty assignment.

We will discard a small fraction of inputs to control the conditional
law of $\mathbf a_2$. For a constant $\gamma_1>1$ and $\mathbf a_2$ uniform on a nonempty
subset of $\mathcal V_{2d-pr}^2$, consider the condition
\begin{equation}\label{eq:remaining-source}
 \Pr[\mathbf a_2|_{\mathcal D}=\mathbf v]\le
 \gamma_1^{\lceil j/p\rceil}q^{-2j}
 \qquad (j=\deg\mathcal D\le pj_0,\ \mathbf v\in\mathcal R_{\mathcal D}^2).
\end{equation}

\begin{lemma}\label{lem:conditional-values}
For some $\gamma_1>1$ depending only on $\delta_0$, there are events
$\mathcal B_{\mathcal H}$ in $\mathbf a_1$, empty for excluded $\mathcal H$,
such that
\[
 \E_{\mathcal H}\!\left[\TV(\pi_{\mathcal H},\upsilon_{\mathcal R_{\mathcal N_{\mathcal H}}^2})
    +\omega_0(\mathcal B_{\mathcal H})\right]\le5\delta_0+o(1)
\]
uniformly over the choices of $\mathcal S_0,s,\mathbf a_0$ in Lemma~\ref{lem:one-set}.
For each nonexcluded $\mathcal H$ and $\mathbf z$ with $\pi_{\mathcal H}(\mathbf z)>0$,
delete from $\mathcal S_{\mathbf z}$ every $\mathbf a_2$ for which
$\mathsf l(\mathbf z)+s_{\mathcal N_{\mathcal H}}\mathbf a_2\in\mathcal B_{\mathcal H}$.
Each nonempty set left by this deletion has density at least
$\delta_0^2\ee^{-2t}$ and satisfies~\eqref{eq:remaining-source}.
\end{lemma}

Section~\hyperlink{proof:lem:conditional-values}{\ref*{sec:prefix-tests}}
proves Lemma~\ref{lem:conditional-values} by controlling the probability
of a union of deleted assignments that can depend on $\mathbf z$.

The second estimate applies to each nonempty class left after these
deletions. Fix a nonexcluded $\mathcal H$ and let
$\nu_{\mathbf B}$ be the law of uniform $\mathbf B$ conditioned on
invertibility of $\mathbf B|_{\mathcal L}$. The event has positive
probability by Lemma~\ref{lem:local-values}, since $r\le d+1$.
For $\mathcal L$ empty the condition is vacuous. Write
$\nu=\nu_{\mathbf B}\otimes\upsilon_{\mathcal V_{2d-pr}^2}$.
Draw $\mathbf B\sim\nu_{\mathbf B}$, uniform
$\mathbf h'\in(\mathcal V_{d-pr}^{\mathcal H})^2$ and uniform
$\mathbf a_2$ in a subset of density at least $\delta_0^2\ee^{-2t}$
satisfying~\eqref{eq:remaining-source}, independently.

\begin{lemma}\label{lem:residual}
For fixed $\delta_0$ and $\gamma_1$, uniformly over the choices of
$\mathcal L$, nonexcluded $\mathcal H$ and subsets specified above,
\[
 \TV\bigl(\operatorname{Law}(\mathbf B,\mathbf B\mathbf h'-\mathbf a_2),\nu\bigr)=o(1).
\]
\end{lemma}

We prove Lemma~\ref{lem:residual} in Section~\hyperlink{proof:lem:residual}{\ref*{sec:rank}}.

\begin{proof}[Proof of Lemma~\ref{lem:one-set}]\hypertarget{proof:lem:one-set}{}
Conditioning on $\mathbf a\in\mathcal S_0$ leaves $\mathcal H,\mathbf B$
independent and uniform. We separate the local values of $\mathbf b$
on $\mathcal L$, the additional orbit layers, and the remaining coefficients.
Lemma~\ref{lem:residual} controls the last of these.

\paragraph{Fix the local value on $\mathcal L$.}
Fix a nonexcluded $\mathcal H$. A local matrix at a point of degree
$e$ is invertible exactly when its first layer is invertible. By
Lemma~\ref{lem:local-values} this layer is uniform in
$\mathbb F_{q^e}^{2\times2}$, so
\[
 \Pr_{\mathbf B}[\mathbf B|_{\mathcal L}\text{ is not invertible}]
 \le\sum_{v\in\supp\mathcal L}[1-(1-q^{-2e_v})(1-q^{-e_v})]\le2r/q ,
\]
where $e_v$ is the degree of $v$. In both laws condition on invertibility,
so $\mathbf B\sim\nu_{\mathbf B}$.

By Lemma~\ref{lem:orbit-data}\textup{(iii)}, $\deg\mathcal D_{\mathcal H}=r\le d/p+1$.
Hence restriction to $\mathcal D_{\mathcal H}$ is onto by
Lemma~\ref{lem:local-values}. Since $\mathcal H$ is not excluded,
Lemma~\ref{lem:quotient-data} transfers these values bijectively to $\mathcal L$.
Thus invariant forms realize every local value on $\mathcal L$.
\[
 \mathcal V_{d/p}\twoheadrightarrow\mathcal R_{\mathcal D_{\mathcal H}}
 \xrightarrow[\text{pullback}]{\cong}\mathcal R_{\mathcal L},
 \qquad \mathcal V_d^{\mathcal H}\twoheadrightarrow\mathcal R_{\mathcal L}.
\]
Fix a linear right inverse of restriction and use it componentwise to lift $(\mathbf B|_{\mathcal L})^{-1}(\mathbf a_0|_{\mathcal L}+\mathbf b|_{\mathcal L})$ to $\mathbf h_0\in(\mathcal V_d^{\mathcal H})^2$.

Define $\mathbf b_1$ in both laws and $\mathbf h'$ in the planted law by
\[
 \mathbf b_1=\frac{\mathbf b-\mathbf B\mathbf h_0+\mathbf a_0}{s_{\mathcal L}},
 \qquad
 \mathbf h'=\frac{\mathbf h-\mathbf h_0}{s_{\mathcal L_{\mathcal H}}}
 .
\]
The choice of $\mathbf h_0$ gives $(\mathbf b-\mathbf B\mathbf h_0+\mathbf a_0)|_{\mathcal L}=\mathbf0$, so $\mathbf b_1\in\mathcal V_{2d-r}^2$. Under the planted distribution, $\mathbf a|_{\mathcal L}=\mathbf a_0|_{\mathcal L}$ and $\mathbf b=\mathbf B\mathbf h-\mathbf a$. Hence
\[
 (\mathbf h-\mathbf h_0)|_{\mathcal L}=\mathbf0
 \Longrightarrow(\mathbf h-\mathbf h_0)|_{\mathcal L_{\mathcal H}}=\mathbf0
 \Longrightarrow\mathbf h'\in(\mathcal V_{d-pr}^{\mathcal H})^2 .
\]
Invariance preserves zeros and multiplicities along the orbit, and division by the invariant form preserves invariance. For fixed $\mathbf B$, the inverse formulas are
\[
 \mathbf b=s_{\mathcal L}\mathbf b_1+\mathbf B\mathbf h_0-\mathbf a_0,
 \qquad \mathbf h=\mathbf h_0+s_{\mathcal L_{\mathcal H}}\mathbf h'.
\]
For every $\mathbf b|_{\mathcal L}$, these recover the corresponding coordinates, so both changes of coordinates are bijections. Using $\mathbf a+\mathbf b=\mathbf B\mathbf h$,
\begin{equation}\label{eq:planted-residual}
 \mathbf a_1+\mathbf b_1=s_{\mathcal N_{\mathcal H}}\mathbf B\mathbf h' .
\end{equation}

\paragraph{Separate the additional local values.}
As for $\mathbf a_1$, put
$\mathbf b_2=(\mathbf b_1-\mathsf l(\mathbf b_1|_{\mathcal N_{\mathcal H}}))/s_{\mathcal N_{\mathcal H}}$
in $\mathcal V_{2d-pr}^2$.
The inverse $\mathbf b_1=\mathsf l(\mathbf b_1|_{\mathcal N_{\mathcal H}})+s_{\mathcal N_{\mathcal H}}\mathbf b_2$ gives, for the uniform query distribution conditioned on invertibility,
\[
 (\mathbf B,\mathbf b|_{\mathcal L},\mathbf b_1|_{\mathcal N_{\mathcal H}},\mathbf b_2)\sim
 \nu_{\mathbf B}\otimes\upsilon_{\mathcal R_{\mathcal L}^2}\otimes\upsilon_{\mathcal R_{\mathcal N_{\mathcal H}}^2}\otimes\upsilon_{\mathcal V_{2d-pr}^2}.
\]
Under the planted distribution, restrict \eqref{eq:planted-residual} to $\mathcal N_{\mathcal H}$ and use linearity of $\mathsf l$ to cancel the lifts. This gives
\begin{equation}\label{eq:source-residual}
 \mathbf b_1|_{\mathcal N_{\mathcal H}}=-\mathbf a_1|_{\mathcal N_{\mathcal H}},
 \qquad \mathbf a_2+\mathbf b_2=\mathbf B\mathbf h'.
\end{equation}
For each $\mathbf z$ with $\pi_{\mathcal H}(\mathbf z)>0$, the bijection between
$\mathbf h$ and $(\mathbf b|_{\mathcal L},\mathbf h')$ for fixed $\mathbf B$
and the independence of $\mathbf a_1$ from $(\mathbf B,\mathbf h)$ give
\[
 \operatorname{Law}\bigl(\mathbf B,\mathbf b|_{\mathcal L},\mathbf h',\mathbf a_2\mid
 \mathbf a_1|_{\mathcal N_{\mathcal H}}=\mathbf z\bigr)=
 \nu_{\mathbf B}\otimes\upsilon_{\mathcal R_{\mathcal L}^2}
 \otimes\upsilon_{(\mathcal V_{d-pr}^{\mathcal H})^2}\otimes\upsilon_{\mathcal S_{\mathbf z}} .
\]

\paragraph{Combine the two estimates.}
The factor $\mathbf b|_{\mathcal L}$ is independent and uniform in both laws.
Let $\mu$ be the planted law of $(-\mathbf b_1|_{\mathcal N_{\mathcal H}},\mathbf B,\mathbf b_2)$. By~\eqref{eq:source-residual}, its first marginal is $\pi_{\mathcal H}$. Write $\mu_{\mathbf z}$ for the law of $(\mathbf B,\mathbf B\mathbf h'-\mathbf a_2)$ given the first coordinate $\mathbf z$ with $\pi_{\mathcal H}(\mathbf z)>0$. Under the uniform query law, negation preserves uniformity, so the target law is $\upsilon_{\mathcal R_{\mathcal N_{\mathcal H}}^2}\otimes\nu$. Inserting $\pi_{\mathcal H}\otimes\nu$ gives
\[
 \TV(\mu,\upsilon_{\mathcal R_{\mathcal N_{\mathcal H}}^2}\otimes\nu)
 \le \TV(\pi_{\mathcal H},\upsilon_{\mathcal R_{\mathcal N_{\mathcal H}}^2})
 +\sum_{\mathbf z:\,\pi_{\mathcal H}(\mathbf z)>0}\pi_{\mathcal H}(\mathbf z)\,\TV(\mu_{\mathbf z},\nu).
\]
For fixed $\mathbf z$, the inputs discarded in
Lemma~\ref{lem:conditional-values} contribute at most their conditional
probability. In each nonempty class left after deletion, $\mathbf a_2$
is uniform on a set satisfying the hypotheses of Lemma~\ref{lem:residual}.
Averaging its bound over $\mathbf z$ gives
\[
 \sum_{\mathbf z:\,\pi_{\mathcal H}(\mathbf z)>0}\pi_{\mathcal H}(\mathbf z)\,\TV(\mu_{\mathbf z},\nu)
 \le\omega_0(\mathcal B_{\mathcal H})+o(1).
\]
\par\Needspace{8\baselineskip}
By~\eqref{eq:excluded}, excluded subgroups contribute at most
$O(pr^2/q)$. For the other subgroups, singular local matrices contribute
at most $2r/q$. Averaging over $\mathcal H$ gives
\[
 \TV\bigl(\mu_1(z\mid\mathbf a\in\mathcal S_0),\upsilon_{\mathcal Z}\bigr)
 \le O(pr^2/q)+2r/q
 +\E_{\mathcal H}\!\left[\TV(\pi_{\mathcal H},\upsilon_{\mathcal R_{\mathcal N_{\mathcal H}}^2})
 +\omega_0(\mathcal B_{\mathcal H})\right]+o(1).
\]
Since $r=O(pt)$ and $p^2t^2=o(d)$, the first two terms are $o(1)$.
Lemma~\ref{lem:conditional-values} now gives the bound.
\end{proof}

It remains to prove the two estimates used above. We start with
Lemma~\ref{lem:conditional-values}, which controls both terms in the expectation.

\subsection{Local Values and the Cost of Discarding Inputs}\label{sec:prefix-tests}

We need a distribution that approximates the probability of every
event on $\mathbf a_1|_{\mathcal N_{\mathcal H}}$ and of each union
of deleted assignments. Estimating a union one assignment at a time
would introduce an error for every term.

\paragraph{Tests on prefixes.}
Fix a finite field $\Fq$ and a finite set of positions $\mathcal V$. At each $v\in\mathcal V$ fix positive integers $e_v,n_v$. An input $\mathbf k$ consists of $n_v$ layers $\mathbf k_{v,i}\in\Fq^{2e_v}$ at each $v$. For integers $0\le j_v\le n_v$, define the input space, the prefix indexed by $\mathbf j=(j_v)_v$, and its degree by
\[
 \mathcal K=\prod_{v\in\mathcal V}(\Fq^{2e_v})^{n_v},\qquad
 \mathbf k_{\le\mathbf j}=(\mathbf k_{v,i}:v\in\mathcal V,\ 1\le i\le j_v),\qquad
 \deg\mathbf j=\sum_ve_vj_v.
\]
For an integer $d_0\ge0$, a distribution $\nu_0$ on $\mathcal K$ is \emph{prefix-uniform through degree $d_0$} if every prefix of degree at most $d_0$ is uniform.

A disjunction of prefix assignments $\mathbf k_{\le\mathbf j}=\mathbf k'$
is a formula in disjunctive normal form (DNF). We call it a \emph{prefix DNF}. Its width is the largest prefix degree among its terms. A test is a Boolean function on $\mathcal K$, identified with the
event on which it is $1$. With core $\mathbf k_{\le\mathbf j_0}$, fixing
the core value leaves $l'\ge0$ terms with prefixes
$\mathbf j_i\ge\mathbf j_0$ coordinatewise and values $\mathbf k'_i$ on
their additional layers. The test is the disjunction
\[
 \bigvee_{i=1}^{l'}\mathbf 1\bigl\{(\mathbf k_{v,i'}:v\in\mathcal V,\ j_{0,v}<i'\le j_{i,v})=\mathbf k'_i\bigr\}
\]
or its complement. The core degree is $\deg\mathbf j_0$. The width is the largest additional degree $\deg\mathbf j_i-\deg\mathbf j_0$ over all terms and core values. An empty disjunction is false and has width zero.

Fix a finite family $\mathcal T$ of tests closed under complementation. Each test has core degree at most $k_0\ge0$, width at most $w\ge1$, and at most $l\ge1$ terms per core value. Let $\nu_0$ be prefix-uniform through degree $d_0$ and let $\omega_0$ be a distribution on $\mathcal K$ with $\omega_0\le\ee^s\nu_0$ for some $s\ge0$.

\begin{theorem}[Product replacement distribution]\label{thm:prefix-model}
For each $0<\eta<1/10$, there is a constant $c_\eta$ depending only on $\eta$ such that if
\begin{equation}\label{eq:prefix-model-budget}
 d_0\ge c_\eta\bigl[(s+1)k_0+w\ln(2q)\bigl(1+\ln(l+1)+s\bigr)\bigr],
\end{equation}
then some distribution $\omega_1\le\ee^s\upsilon_{\mathcal K}$ satisfies
\[
 \KL(\omega_1\Vert\upsilon_{\mathcal K})\le s,\qquad
 \bigl|\E_{\omega_0}\mathsf h-\E_{\omega_1}\mathsf h\bigr|\le\eta
 \quad\text{for every }\mathsf h\in\mathcal T.
\]
\end{theorem}

Section~\hyperlink{proof:thm:prefix-model}{\ref*{sec:replacement-proof}}
proves Theorem~\ref{thm:prefix-model} using the Fourier approximation
of prefix DNFs in Section~\ref{sec:prefix-fourier}. The deletion events
below have empty core in Step~1 and core $\mathcal N_{\mathcal H}$ in Step~3.

\begin{proof}[Proof of Lemma~\ref{lem:conditional-values}]\hypertarget{proof:lem:conditional-values}{}
Return to $\mathcal S_0$ and the distribution $\omega_0$ of $\mathbf a_1$
in Section~\ref{sec:one-set}. Recall that $\gamma_0=2$. Set
\[
 \gamma_2=\frac{8(1+\ln2)\gamma_0}{\delta_0},\qquad
 \gamma_1=\frac{\gamma_2(1+\ln(1/\delta_0))}{\delta_0}.
\]

\paragraph{Step 1. Replace the distribution of the layers.}
For each closed point $v$, write $e_v=\deg v$. To include every prefix
of degree at most $2d-r+1$, take
\[
 \mathcal K=\prod_{v:\,e_v\le2d-r+1}
 \prod_{i=1}^{\lfloor(2d-r+1)/e_v\rfloor}\Fq^{2e_v}.
\]
For an effective divisor $\mathcal D$ with multiplicities within these layer limits, write $\mathbf k|_{\mathcal D}$ for the prefix of $\mathbf k\in\mathcal K$ that reads the multiplicity of $\mathcal D$ at each point. Its value space is $\mathcal R_{\mathcal D}^2$. Call the event
$\{\mathbf k:\mathbf k|_{\mathcal D}=\mathbf z\}$ for any
$\mathbf z\in\mathcal R_{\mathcal D}^2$ a complete assignment of degree
$\deg\mathcal D$. Map $\mathbf a_1$ to all its layers in $\mathcal K$. Let $\nu_0$ be the resulting distribution for uniform $\mathbf a_1\in\mathcal V_{2d-r}^2$, and let $\omega_0$ also denote the resulting layer distribution for uniform $\mathbf a\in\mathcal S_0$. Lemma~\ref{lem:local-values} gives
\[
 \nu_0[\mathbf k|_{\mathcal D}=\mathbf z]=q^{-2\deg\mathcal D}
 \quad(\deg\mathcal D\le2d-r+1,\ \mathbf z\in\mathcal R_{\mathcal D}^2).
\]
An event in $\mathcal K$ corresponds to its preimage under the layer
map. Before applying the map, conditioning a uniform
$\mathbf a\in\mathcal X_{s,\mathbf a_0}$ on the set $\mathcal S_0$ of
density $\theta$ multiplies probabilities by at most $\theta^{-1}$.
Thus $\omega_0\le\theta^{-1}\nu_0\le\ee^{2t}\nu_0$ also holds on $\mathcal K$.

The first deletions will use the replacement distribution. The test
family below includes all unions of assignments that the deletion
procedure can produce.
To bound the number of terms, consider a sequence of deletions. Let $\beta_i$ be the fraction of the current mass deleted at step $i$, and stop when the remaining fraction is below $\xi\in\{1/2,\delta_0\}$. If the process executes $l\ge1$ steps, the fraction before the last step is at least $\xi$. Since $\beta_i\le-\ln(1-\beta_i)$,
\begin{equation}\label{eq:peel-sum}
 \sum_{i=1}^l\beta_i\le1-\ln\prod_{i=1}^{l-1}(1-\beta_i)\le1+\ln(1/\xi).
\end{equation}
Each removed assignment below has degree $1\le j\le pj_0$ and removes a fraction greater than $q^{-2j}$. Hence each process has at most $(1+\ln(1/\delta_0))q^{2pj_0}$ terms.

Let $\mathcal T$ consist of the following events and their complements.
The core $\mathcal N$ is empty or equals $\mathcal N_{\mathcal H}$ for a
nonexcluded subgroup. Choose $\mathcal C\subseteq\mathcal R_{\mathcal N}^2$.
For each core value $\mathbf z\in\mathcal R_{\mathcal N}^2$, choose
$l_{\mathbf z}\le(1+\ln(1/\delta_0))q^{2pj_0}$ effective divisors
$\mathcal D_{\mathbf z,i}$ of degree at most $pj_0$ and corresponding
values $\mathbf z_i'\in\mathcal R_{\mathcal N+\mathcal D_{\mathbf z,i}}^2$
that restrict to $\mathbf z$ on the core. The events have the forms
\[
 \{\mathbf k|_{\mathcal N}\in\mathcal C\},\qquad
 \bigcup_{\mathbf z\in\mathcal R_{\mathcal N}^2}
 \left(\{\mathbf k|_{\mathcal N}=\mathbf z\}\cap
 \bigcup_{i=1}^{l_{\mathbf z}}
 \{\mathbf k|_{\mathcal N+\mathcal D_{\mathbf z,i}}=\mathbf z_i'\}\right).
\]
By Lemma~\ref{lem:local-values}, after fixing the core value, $\mathbf a_2|_{\mathcal D_{\mathbf z,i}}$ corresponds bijectively to the additional layers of $\mathbf a_1$ on $\mathcal N+\mathcal D_{\mathbf z,i}$. The first class controls the entire distribution of the core in Step~2.
The second class allows a different prefix DNF for each core value.

Apply Theorem~\ref{thm:prefix-model} with $s=2t$, $\eta=\delta_0/8$ and core degree at most $(p-1)r$. Since $r=O(pt)$ and $pj_0\ln(2q)=O(pt)$, the right side of \eqref{eq:prefix-model-budget} is $O_{\delta_0}(p^2t^2)=o(d)$ and is at most $2d-r+1$. The theorem gives a distribution satisfying
\begin{equation}\label{eq:layer-replacement}
 \omega_1\le\ee^{2t}\upsilon_{\mathcal K},
 \qquad |\omega_1(\mathcal B)-\omega_0(\mathcal B)|\le\delta_0/8
 \quad(\mathcal B\in\mathcal T).
\end{equation}

\emph{Bounding the probability of each assignment.}
Starting with $\omega_1$, repeatedly remove a complete assignment of degree $1\le j\le pj_0$ whose current probability exceeds $\gamma_2^{\lceil j/p\rceil}q^{-2j}$. Stop if the remaining fraction falls below $1/2$. Let $\mathcal B_0$ be the union of removed assignments and let $j_i$
be the degree of the assignment removed at step $i$.
By \eqref{eq:local-source} and \eqref{eq:peel-sum},
\[
 \omega_0(\mathcal B_0)\le\sum_i\gamma_0^{\lceil j_i/p\rceil}q^{-2j_i}
 \le\frac{\gamma_0}{\gamma_2}\sum_i\beta_i
 \le\frac{(1+\ln2)\gamma_0}{\gamma_2}=\frac{\delta_0}8 ,
\]
The union $\mathcal B_0$ is a prefix DNF with empty core. Its width is
at most $pj_0$, and~\eqref{eq:peel-sum} bounds its number of terms.
Thus~\eqref{eq:layer-replacement} applies to the entire union and gives
$\omega_1(\mathcal B_0)\le\omega_0(\mathcal B_0)+\delta_0/8\le\delta_0/4$. Thus at least half the mass remains when the process stops. Let $\omega_2$ be $\omega_1$ conditioned on the complement of $\mathcal B_0$. Every complete assignment of degree $j\le pj_0$ then has $\omega_2$ probability at most $\gamma_2^{\lceil j/p\rceil}q^{-2j}$, and
\begin{equation}\label{eq:omega-two}
 \omega_2\le2\ee^{2t}\upsilon_{\mathcal K},\qquad
 |\omega_2(\mathcal B)-\omega_0(\mathcal B)|\le3\delta_0/8\quad(\mathcal B\in\mathcal T).
\end{equation}

\paragraph{Step 2. Bound the distance of the local values from uniform.}
Index the field coordinates of $\mathcal K$ by $\mathcal O=[\dim_{\Fq}\mathcal K]$ in a fixed order. For $\mathcal C\subseteq\mathcal O$, write $\mathbf k(\mathcal C)$ for the
tuple of those coordinates, $(\omega_2)_{\mathcal C}$ for its law under
$\omega_2$, and $\upsilon_{\mathcal C}$ for the uniform law on those
coordinates. Set $\mathsf K(\mathcal C)=\KL((\omega_2)_{\mathcal C}\Vert\upsilon_{\mathcal C})$.
For $\mathbf k\sim\omega_2$ and $i\in\mathcal O\setminus\mathcal C$,
write $\Ent(\mathbf k(i)\mid\mathbf k(\mathcal C))$ for the mean entropy
of the conditional law of $\mathbf k(i)$ given $\mathbf k(\mathcal C)$.
The chain rule gives
\[
 \mathsf K(\mathcal C\cup\{i\})-\mathsf K(\mathcal C)=\ln q-\Ent(\mathbf k(i)\mid\mathbf k(\mathcal C)).
\]
Conditional entropy is at most $\ln q$ and does not increase with $\mathcal C$, so the increment is nonnegative and nondecreasing in $\mathcal C$. Let $w_i=\mathsf K([i])-\mathsf K([i-1])$, with $[0]=\varnothing$. Then
\[
 \mathsf K(\mathcal C)
 =\sum_{i\in\mathcal C}[\mathsf K(\mathcal C\cap[i])-\mathsf K(\mathcal C\cap[i-1])]
 \le\sum_{i\in\mathcal C}w_i,\qquad
 \sum_{i\in\mathcal O}w_i=\mathsf K(\mathcal O)\le2t+\ln2 .
\]
The last inequality uses~\eqref{eq:omega-two}. Let $\mathcal O_{\mathcal H}$
index the coordinates of $\mathbf k|_{\mathcal N_{\mathcal H}}$.
A coordinate can occur only if its closed point lies in
$\supp\mathcal N_{\mathcal H}$. Hence~\eqref{eq:new-coverage} gives
\[
 \E_{\mathcal H}\mathsf K(\mathcal O_{\mathcal H})
 \le\sum_{i\in\mathcal O}w_i\Pr_{\mathcal H}[i\in\mathcal O_{\mathcal H}]
 \le\frac{r(p-1)}{q-1}(2t+\ln2)=o(1),
\]
using $r=O(pt)$ and Lemma~\ref{lem:parameters}(3). The law $\pi_{\mathcal H}$ of $\mathbf a_1|_{\mathcal N_{\mathcal H}}$ is the marginal $(\omega_0)_{\mathcal O_{\mathcal H}}$. Apply \eqref{eq:omega-two} to the first class of tests, then Pinsker and Jensen, to get
\begin{equation}\label{eq:Z-uniform}
 \E_{\mathcal H}\TV\bigl((\omega_0)_{\mathcal O_{\mathcal H}},\upsilon_{\mathcal O_{\mathcal H}}\bigr)
 \le\frac{3\delta_0}8+\Bigl(\frac12\E_{\mathcal H}\mathsf K(\mathcal O_{\mathcal H})\Bigr)^{1/2}=3\delta_0/8+o(1).
\end{equation}

\paragraph{Step 3. Remove frequent assignments within each class.}
Fix a nonexcluded $\mathcal H$. For $\mathbf z\in\mathcal R_{\mathcal N_{\mathcal H}}^2$, let $\theta_{\mathbf z}$ be the density of $\mathcal S_{\mathbf z}$ in $\mathcal V_{2d-pr}^2$, with density zero for an empty class. For uniform $\mathbf a\in\mathcal X_{s_{\mathcal L},\mathbf a_0}$ the bijection $\mathbf a_1=\mathsf l(\mathbf z)+s_{\mathcal N_{\mathcal H}}\mathbf a_2$ makes $(\mathbf z,\mathbf a_2)$ uniform on the product. Thus
\[
 (\omega_0)_{\mathcal O_{\mathcal H}}(\mathbf z)=
 \upsilon_{\mathcal O_{\mathcal H}}(\mathbf z)\,\frac{\theta_{\mathbf z}}\theta,
 \qquad
 \sum_{\mathbf z:\,\theta_{\mathbf z}<\delta_0\theta}(\omega_0)_{\mathcal O_{\mathcal H}}(\mathbf z)
 \le\delta_0.
\]
Discard these classes. In each other class, let $\mathcal S'_{\mathbf z}$ be the set of $\mathbf a_2$ values not yet deleted. While at least a $\delta_0$ fraction remains, delete any assignment on an effective divisor $\mathcal D$ of degree $1\le j\le pj_0$ and value $\mathbf v\in\mathcal R_{\mathcal D}^2$ such that
\[
 \Pr_{\mathbf a_2\sim\upsilon_{\mathcal S'_{\mathbf z}}}
 [\mathbf a_2|_{\mathcal D}=\mathbf v]>\gamma_1^{\lceil j/p\rceil}q^{-2j}.
\]
If the remaining fraction falls below $\delta_0$, discard the rest of that class. Let $\mathcal B'_{\mathcal H}$ be the union of deleted assignments,
each including its core condition $\mathbf z$. For fixed $\mathbf z$,
each equality $\mathbf a_2|_{\mathcal D}=\mathbf v$ fixes the additional
layers of $\mathbf a_1$ on $\mathcal N_{\mathcal H}+\mathcal D$.
The resulting prefix DNF has width at most $pj_0$, and
\eqref{eq:peel-sum} bounds the number of terms for each $\mathbf z$.
Hence $\mathcal B'_{\mathcal H}$ belongs to the second class of tests in $\mathcal T$. Let $\mathcal B_{\mathcal H}$ be the union of $\mathcal B'_{\mathcal H}$ and the classes discarded in full. For excluded $\mathcal H$, set both events to the empty set. The two discarded fractions give
\[
 \omega_0(\mathcal B_{\mathcal H})\le 2\delta_0+\omega_0(\mathcal B'_{\mathcal H}).
\]
Each retained class has density at least $\delta_0\theta_{\mathbf z}\ge\delta_0^2\ee^{-2t}$ in $\mathcal V_{2d-pr}^2$. Its conditional probability for every complete assignment of degree $j\le pj_0$ is at most $\gamma_1^{\lceil j/p\rceil}q^{-2j}$, since no assignment satisfying the deletion condition remains.

\paragraph{Step 4. Bound the deleted mass.}
By~\eqref{eq:omega-two}, it suffices to bound
$\omega_2(\mathcal B'_{\mathcal H})$. To estimate each term given the core,
we first replace the coordinates at points of $\supp\mathcal N_{\mathcal H}$
by independent uniform coordinates. Let $\mathcal O_{\mathcal H}^+$ be the set of all coordinates in $\mathcal K$ at those points, and set
\[
 \omega_{\mathcal H}=\upsilon_{\mathcal O_{\mathcal H}^+}\otimes(\omega_2)_{\mathcal O\setminus\mathcal O_{\mathcal H}^+}.
\]
Given a core value, consider a term deleted at step $i$ within that
class. Let $\beta_i$ be the fraction it removes, $j$ its added degree,
and $j'$ the added degree outside $\mathcal O_{\mathcal H}^+$. The
assignment bound for $\omega_2$ in Step~1 gives
\[
 \omega_{\mathcal H}[\text{the term holds}\mid\text{the core value}]
 \le q^{-2(j-j')}\gamma_2^{\lceil j'/p\rceil}q^{-2j'}
 \le(\gamma_2/\gamma_1)\beta_i ,
\]
The last inequality uses $j'\le j$, $j\ge1$, and the deletion condition in Step~3. A union bound and \eqref{eq:peel-sum}, followed by an average over core values, give
$\omega_{\mathcal H}(\mathcal B'_{\mathcal H})\le(1+\ln(1/\delta_0))\gamma_2/\gamma_1=\delta_0$.

To transfer this bound to $\omega_2$, we compare the two distributions
on a random subset of coordinates that contains each term with probability
at least $1/2$. Set $l=2[(p-1)r+pj_0]$ and $\eta_1=1-1/(2l)$. Independently retain each coordinate with probability $\eta_1$, giving $\mathcal C\subseteq\mathcal O$ independent of $\mathcal H$. Let $\mathcal B'_{\mathcal H,\mathcal C}$ be the union of terms of $\mathcal B'_{\mathcal H}$ whose coordinates all lie in $\mathcal C$. A term reads at most $l$ coordinates including the core, so
$\eta_1^l\ge1/2$ gives
\[
 \tfrac12\omega_2(\mathcal B'_{\mathcal H})
 \le\E_{\mathcal C}\omega_2(\mathcal B'_{\mathcal H,\mathcal C}),\qquad
 \omega_{\mathcal H}(\mathcal B'_{\mathcal H,\mathcal C})\le\omega_{\mathcal H}(\mathcal B'_{\mathcal H})\le\delta_0.
\]
The event $\mathcal B'_{\mathcal H,\mathcal C}$ reads only $\mathcal C$. The chain rule and the monotonicity from Step~2 give
\[
 \KL\bigl((\omega_2)_{\mathcal C}\Vert(\omega_{\mathcal H})_{\mathcal C}\bigr)
 =\mathsf K(\mathcal C)-\mathsf K(\mathcal C\setminus\mathcal O_{\mathcal H}^+)
 \le\sum_{i\in\mathcal C\cap\mathcal O_{\mathcal H}^+}\bigl[\mathsf K(\mathcal C)-\mathsf K(\mathcal C\setminus\{i\})\bigr].
\]
For $\eta\in[0,1]$, let $\mathcal C_\eta$ retain each coordinate independently with probability $\eta$, and set $\mathsf J(\eta)=\E[\mathsf K(\mathcal C_\eta)]$. Differentiating the product probabilities yields
\[
 \mathsf J'(\eta)=\sum_{i\in\mathcal O}\E\bigl[\mathsf K(\mathcal C_\eta\cup\{i\})
 -\mathsf K(\mathcal C_\eta\setminus\{i\})\bigr].
\]
The increments are nondecreasing with the coordinate set, so $\mathsf J'$ is nondecreasing. Thus $(1-\eta_1)\mathsf J'(\eta_1)\le\mathsf J(1)-\mathsf J(\eta_1)\le2t+\ln2$. For each $i$, membership in $\mathcal O_{\mathcal H}^+$ means that its
closed point lies in $\supp\mathcal N_{\mathcal H}$. Since $\mathcal C$
is independent of $\mathcal H$, \eqref{eq:new-coverage} gives
\[
 \E_{\mathcal H,\mathcal C}\KL\bigl((\omega_2)_{\mathcal C}\Vert(\omega_{\mathcal H})_{\mathcal C}\bigr)
 \le\frac{r(p-1)}{q-1}\,\eta_1\mathsf J'(\eta_1)
 \le\frac{r(p-1)}{q-1}\cdot\frac{2t+\ln2}{1-\eta_1}
 =O\Bigl(\frac{p^4t^3}q\Bigr)=o(1).
\]
The final step uses $p^4t^3/q=(p^2t^2/d)^2/t$ and Lemma~\ref{lem:parameters}(3). Pinsker and Jensen bound the average difference between the two probabilities of $\mathcal B'_{\mathcal H,\mathcal C}$ by $o(1)$. Applying~\eqref{eq:omega-two} once to the full union $\mathcal B'_{\mathcal H}$
contributes a single error term $3\delta_0/8$ to the bound
\begin{equation}\label{eq:discarded}
 \E_{\mathcal H}\omega_0(\mathcal B_{\mathcal H})
 \le 2\delta_0+\tfrac{3\delta_0}8+\E_{\mathcal H}\omega_2(\mathcal B'_{\mathcal H})
 \le 2\delta_0+\tfrac{3\delta_0}8+2\delta_0+o(1).
\end{equation}
Adding~\eqref{eq:Z-uniform} and~\eqref{eq:discarded} gives
$(2+3/8+2+3/8)\delta_0+o(1)\le5\delta_0+o(1)$.
\end{proof}

Each surviving class now satisfies~\eqref{eq:remaining-source}. This is
the condition on $\mathbf a_2$ needed for the second estimate,
Lemma~\ref{lem:residual}.

\subsection{Uniformity of the Remaining Coefficients}\label{sec:rank}

In the proof of Lemma~\ref{lem:residual}, averaging over $\mathbf h'$
cancels a Fourier frequency unless $\mathbf B$ satisfies a system
of linear equations. The rank of this system controls the probability
of that event. For low ranks we use~\eqref{eq:remaining-source} to
bound the total Fourier mass instead.

Fix $\mathcal H\in\mathcal I$, a multiple $0\le d'\le d$ of $p$, and
$\mathcal W=\mathcal V_{d'}^{\mathcal H}$. For an $\Fq$-vector space
$\mathcal U$, write $\mathcal U^*=\operatorname{Hom}_{\Fq}(\mathcal U,\Fq)$
for its space of linear functionals. For $\bxi\in(\mathcal V_{d+d'}^2)^*$, define $\mathsf L_{\bxi}:\mathcal V_d^2\to\mathcal W^*$ by $\mathsf L_{\bxi}(\mathbf c)(h)=\bxi(\mathbf ch)$, and set $j=\rank\mathsf L_{\bxi}$.
The next lemma identifies the local values that determine a low-rank functional.
\begin{lemma}[Multiplication rank]\label{lem:rank}
If $j\le d'/p$, there is an effective divisor $\mathcal D$ of degree $j$ on the quotient line such that $\bxi$ factors through restriction to $\mathsf P_{\mathcal H}^*\mathcal D$.
\end{lemma}

We prove Lemma~\hyperlink{proof:lem:rank}{\ref*{lem:rank}} at the end of this subsection.

\begin{proof}[Proof of Lemma~\ref{lem:residual}]\hypertarget{proof:lem:residual}{}
Fix a nonexcluded $\mathcal H$ and draw $\mathbf B,\mathbf h',\mathbf a_2$
independently as in Section~\ref{sec:one-set}. Write
$\mathbf b_2=\mathbf B\mathbf h'-\mathbf a_2$ and let
$\theta_0\ge\delta_0^2\ee^{-2t}$ be the density of the set from which
$\mathbf a_2$ is drawn.
Let $\upsilon=\upsilon_{\mathcal V_{2d-pr}^2}$, and let $\mathsf g$ be the density relative to $\upsilon$ of $\mathbf a_2$. Then $\E_\upsilon[\mathsf g^2]=\theta_0^{-1}$. Set $\mathcal W=\mathcal V_{d-pr}^{\mathcal H}$. Fix a nontrivial additive character $\chi:\Fq\to\mathbb C^*$ and, for $\bxi\in(\mathcal V_{2d-pr}^2)^*$, let $\widehat{\mathsf g}(\bxi)=\E_{\mathbf a'\sim\upsilon}[\mathsf g(\mathbf a')\overline{\chi(\bxi(\mathbf a'))}]$. Distinct linear functionals give distinct characters because their difference maps onto $\Fq$. Since the dual and original spaces have the same size, these characters form a Fourier basis.

For fixed $\mathbf B$ the density of $\mathbf b_2$ is $\mathsf g_{\mathbf B}(\mathbf b')=\E_{\mathbf h'\sim\upsilon_{\mathcal W^2}}[\mathsf g(\mathbf B\mathbf h'-\mathbf b')]$. The image $\bxi(\mathbf B\mathcal W^2)$ is an $\Fq$-linear subspace, and the character average on it is $\mathbf 1_{\{\bxi(\mathbf B\mathcal W^2)=\{0\}\}}$. Parseval gives
\begin{equation}\label{eq:source-fourier}
 \E_{\mathbf B\sim\nu_{\mathbf B}}\E_\upsilon\bigl[(\mathsf g_{\mathbf B}-1)^2\bigr]
 =\sum_{\bxi\ne\mathbf 0}|\widehat{\mathsf g}(\bxi)|^2\Pr_{\mathbf B\sim\nu_{\mathbf B}}\bigl[\bxi(\mathbf B\mathcal W^2)=\{0\}\bigr].
\end{equation}
Let $j=\rank\mathsf L_{\bxi}$ from Lemma~\ref{lem:rank}, with $d'=d-pr$. If $j=0$, that lemma says $\bxi$ depends only on local values on the empty divisor, so $\bxi=\mathbf0$. Thus every term in \eqref{eq:source-fourier} has $j\ge1$. Writing the columns of $\mathbf B$ as $\mathbf c_1,\mathbf c_2$, the two components of $\mathbf h'$ range independently over $\mathcal W$, and
\[
 \{\bxi(\mathbf B\mathcal W^2)=\{0\}\}=\{\mathsf L_{\bxi}(\mathbf c_1)=0,\ \mathsf L_{\bxi}(\mathbf c_2)=0\}.
\]
Before conditioning on invertibility, the columns are independent and uniform, so this event has probability $q^{-2j}$. After conditioning, its probability is at most $q^{-2j}/\Pr[\mathbf B|_{\mathcal L}\text{ is invertible}]$.

For $1\le j\le j_0\le(d-pr)/p$, Lemma~\ref{lem:rank} makes each rank-$j$ frequency depend on local values on $\mathcal L'=\mathsf P_{\mathcal H}^*\mathcal D$ for some divisor $\mathcal D$ of degree $j$. Such a frequency is the composition of a functional $\bxi_0\in(\mathcal R_{\mathcal L'}^2)^*$ and the restriction map. By \eqref{eq:pullback-degree}, $\deg\mathcal L'=pj\le pj_0$. Let $\mathsf g_{\mathcal D}$ be the density of $\mathbf a_2|_{\mathcal L'}$ relative to uniform. The bound~\eqref{eq:remaining-source} gives $\mathsf g_{\mathcal D}\le\gamma_1^j$. Parseval then gives
\[
 \sum_{\bxi:\,\bxi=\bxi_0\circ(\cdot|_{\mathcal L'})\text{ for some }\bxi_0}
 |\widehat{\mathsf g}(\bxi)|^2
 =\E_{\upsilon_{\mathcal R_{\mathcal L'}^2}}[\mathsf g_{\mathcal D}^2]\le\gamma_1^j.
\]
Distinct $\bxi_0$ give distinct frequencies because restriction is onto when $\deg\mathcal L'\le pj_0\le2d-pr+1$.

The degree-$j$ effective divisors on the quotient line correspond to nonzero degree-$j$ forms modulo nonzero scalars. There are $(q^{j+1}-1)/(q-1)\le2q^j$ of them. Sum over these divisors for $j\le j_0$ and use $\sum_{\bxi}|\widehat{\mathsf g}(\bxi)|^2=\theta_0^{-1}$ for $j>j_0$. Equation~\eqref{eq:source-fourier} yields
\[
 \E_{\mathbf B\sim\nu_{\mathbf B}}\E_\upsilon[(\mathsf g_{\mathbf B}-1)^2]
 \le\frac{2\sum_{j=1}^{j_0}(\gamma_1/q)^j+q^{-2(j_0+1)}\theta_0^{-1}}
 {\Pr_{\mathbf B}[\mathbf B|_{\mathcal L}\text{ is invertible}]}=o(1).
\]
The denominator is at least $1-2r/q$. Since $j_0\ge(2t+1)/\ln q$, the second numerator term is at most $\delta_0^{-2}\ee^{-2t-2}$. By Cauchy--Schwarz, we obtain
\[
 \TV\bigl(\operatorname{Law}(\mathbf B,\mathbf b_2),\nu_{\mathbf B}\otimes\upsilon_{\mathcal V_{2d-pr}^2}\bigr)
 \le\tfrac12\bigl(\E_{\mathbf B\sim\nu_{\mathbf B}}\E_\upsilon[(\mathsf g_{\mathbf B}-1)^2]\bigr)^{1/2}
 =o(1).
\]
\end{proof}

It remains to show why low rank forces dependence on local values.
Consider the invariant forms $h$ for which $\bxi(\mathbf c h)=0$ for
all $\mathbf c$. Their common zeros on the quotient line determine which
local values suffice.

\begin{proof}[Proof of Lemma~\ref{lem:rank}]\hypertarget{proof:lem:rank}{}
Let $\mathcal W_0=\{h\in\mathcal W:\bxi(\mathbf ch)=0\ \forall\mathbf c\in\mathcal V_d^2\}$. By \eqref{eq:invariant-forms}, it corresponds to a space $\mathcal S_0$ of degree-$d'/p$ forms on the quotient line, with $\dim\mathcal S_0=d'/p+1-j>0$. Let $\mathcal D$ be the common zero divisor of $\mathcal S_0$,
taking at each point the minimum zero multiplicity over nonzero forms
in $\mathcal S_0$. Set $j'=\deg\mathcal D$. Since $\mathcal S_0/s_{\mathcal D}\subseteq\mathcal V_{d'/p-j'}$,
\[
 d'/p+1-j=\dim\mathcal S_0\le d'/p-j'+1,\qquad j'\le j.
\]
Choose a nonzero $s_1\in\mathcal S_0/s_{\mathcal D}$. This space has no common zero, so for each geometric zero of $s_1$, at most a $1/q$ fraction of its forms vanish there. Since $s_1$ has at most $d'/p<q$ geometric zeros, some $s_2$ avoids all of them. Thus $s_1,s_2$ are coprime, as are their pullbacks $h_1,h_2$, both of degree $d_1=d'-pj'$.

If $d_1>0$, the map $(s'_1,s'_2)\mapsto s'_1h_1+s'_2h_2$ from $\mathcal V_d^2$ to
$\mathcal V_{d+d_1}$ has kernel $\{(sh_2,-sh_1):s\in\mathcal V_{d-d_1}\}$, and its image has dimension $2(d+1)-(d-d_1+1)=d+d_1+1$. It is therefore onto $\mathcal V_{d+d_1}$. If $d_1=0$, the nonzero constant $h_1$ gives the same conclusion. Applying this to both components and multiplying by the pullback of the common factor gives
\[
 s_{\mathsf P_{\mathcal H}^*\mathcal D}\mathcal V_{d+d_1}^2
 \subseteq\operatorname{span}_{\Fq}\{\mathbf ch:\mathbf c\in\mathcal V_d^2,\ h\in\mathcal W_0\}
 \subseteq\ker\bxi .
\]
The left side is the kernel of restriction from $\mathcal V_{d+d'}^2$ to $\mathsf P_{\mathcal H}^*\mathcal D$. Hence $\bxi$ depends only on these local values. For fixed $\mathbf c$, the map $h\mapsto\bxi(\mathbf ch)$ then factors through $s\mapsto s|_{\mathcal D}$ on the quotient line, so $j\le\dim\mathcal R_{\mathcal D}=j'$. Together with $j'\le j$, this gives $j'=j$.
\end{proof}

The rank argument used the description of invariant forms
in Lemma~\ref{lem:quotient-data}. We now prove the three algebraic
lemmas from Section~\ref{sec:local-values}.

\subsection{Proofs of the Algebraic Lemmas}\label{sec:algebra-proofs}

We use divisibility to compute the fibers of restriction and to track
multiplicities under $\mathsf P_{\mathcal H}$.

\begin{proof}[Proof of Lemma~\ref{lem:local-values}]\hypertarget{proof:lem:local-values}{}
For each closed point $v$, let $s_v$ be its defining form. The $s_v$ are
pairwise coprime, so for $s\in\mathcal V_j$,
\[
 s|_{\mathcal L}=0
 \iff s_v^{\mathcal L(v)}\mid s\ \ (\forall v\in\supp\mathcal L)
 \iff s_{\mathcal L}\mid s .
\]
The kernel is $s_{\mathcal L}\mathcal V_{j-r}$. Since $r\le j+1$,
\[
 \dim\mathcal V_j-\dim\mathcal V_{j-r}=r
 =\sum_{v\in\supp\mathcal L}\mathcal L(v)\deg v
 =\dim\mathcal R_{\mathcal L}.
\]
Thus restriction is onto. Each fiber on pairs is a coset
$\mathbf a_0+s_{\mathcal L}\mathcal V_{j-r}^2$ of probability
$q^{2(j-r+1)}/q^{2(j+1)}=q^{-2r}$. Multiplication by $s_{\mathcal L}$
is injective, so the representation is unique.

For $\mathbf a_1,\mathbf a'_1\in\mathcal V_{j-r}^2$, cancel $s_{\mathcal L}$
in the divisibility condition for $\mathcal L+\mathcal L'$ to obtain
\[
 (\mathbf a_0+s_{\mathcal L}\mathbf a_1)|_{\mathcal L+\mathcal L'}
 =(\mathbf a_0+s_{\mathcal L}\mathbf a'_1)|_{\mathcal L+\mathcal L'}
 \iff s_{\mathcal L'}\mid(\mathbf a_1-\mathbf a'_1)
 \iff \mathbf a_1|_{\mathcal L'}=\mathbf a'_1|_{\mathcal L'} .
\]
This gives an affine injection. Surjectivity of restriction to
$\mathcal L+\mathcal L'$ gives a lift of every extension of
$\mathbf a_0|_{\mathcal L}$, and every such lift lies in the coset above.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:quotient-data}]\hypertarget{proof:lem:quotient-data}{}
Put $P(T)=h_{\mathcal H}(T,1)=T^p-\sigma^{p-1}T$. For
$h\in\mathcal V_j^{\mathcal H}$, let $f(T)=h(\mathbf S(T,1)^\top)$.
Write $f=Pa+b$ with $\deg b<p$. Uniqueness of division gives
\[
 f(T+\sigma)=f(T),\quad P(T+\sigma)=P(T)
 \ \Longrightarrow\ a(T+\sigma)=a(T),\quad b(T+\sigma)=b(T).
\]
Since $b-b(0)$ vanishes on $\mathbb F_p\sigma$, it is zero. Iterating on
$a$ and homogenizing gives
\[
 f=\sum_{i=0}^{j/p}a_iP^i,\qquad
 h(\bv)=\sum_{i=0}^{j/p}a_i h_{\mathcal H}^i(V^p)^{j/p-i}.
\]
Both generators are invariant, and $\deg P^i=pi$ gives uniqueness.
This proves~\eqref{eq:invariant-forms}.

The two coordinates $h_{\mathcal H},V^p$ have degree $p$, lie in
$\Fq[U,V]$, and have no common projective zero since $h_{\mathcal H}(U,0)=U^p$.
Thus $\mathsf P_{\mathcal H}$ is well defined and commutes with Frobenius.
In the chart $T=U/V$, the fiber through $t\in\overline{\mathbb F}_q$ is
a single orbit of simple roots, since
\[
 P(T)-P(t)=\prod_{a\in\mathbb F_p}(T-t-a\sigma),
 \qquad P'(T)=-\sigma^{p-1}\ne0.
\]
Only $u_{\mathcal H}$ maps to infinity. With $z=V/U$, the reciprocal
coordinate on the target pulls back to
\[
 \frac{V^p}{h_{\mathcal H}(U,V)}
 =\frac{z^p}{1-\sigma^{p-1}z^{p-1}},
\]
which has a zero of order $p$ at $z=0$. Each geometric fiber therefore
has total multiplicity $p$, proving~\eqref{eq:pullback-degree}.

For a nonzero form $s$, write $\operatorname{ord}_x s$ for the
multiplicity of the linear factor vanishing at a geometric point $x$.
The two factorizations give, with $s^*=s(h_{\mathcal H},V^p)$,
\[
 \operatorname{ord}_x s^*=
 \begin{cases}
 \operatorname{ord}_{\mathsf P_{\mathcal H}(x)}s,&x\ne u_{\mathcal H},\\
 p\operatorname{ord}_{[1:0]}s,&x=u_{\mathcal H}.
 \end{cases}
\]
For distinct forms $s,s'$ of the same degree, applying the formula
to $s-s'$ gives
$s|_{\mathcal D}=s'|_{\mathcal D}\Rightarrow
 s^*|_{\mathsf P_{\mathcal H}^*\mathcal D}=(s')^*|_{\mathsf P_{\mathcal H}^*\mathcal D}$
The same implication holds when $s=s'$.

Now suppose $\mathcal L$ avoids $u_{\mathcal H}$ and meets each fiber at
most once. Then $\mathsf P_{\mathcal H}$ maps each Frobenius orbit
in the support bijectively to its image. The image divisor $\mathcal D$
with unchanged multiplicities thus has $\deg\mathcal D=\deg\mathcal L$. For $s,s'\in\mathcal V_m$ with
$m+1\ge\deg\mathcal D$, the same multiplicity formula gives
\[
 s|_{\mathcal D}=s'|_{\mathcal D}
 \iff s^*|_{\mathcal L}=(s')^*|_{\mathcal L}.
\]
By Lemma~\ref{lem:local-values}, $s|_{\mathcal D}$ ranges over
$\mathcal R_{\mathcal D}$. Thus $s|_{\mathcal D}\mapsto s^*|_{\mathcal L}$
is a linear injection between spaces of equal dimension, hence an isomorphism.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:orbit-data}]\hypertarget{proof:lem:orbit-data}{}
\emph{Parts \textup{(i)} and \textup{(ii)}.}
The fixed point $u_{\mathcal H}$ is uniform on $\mathcal P$.
Condition on its value.
For distinct $u_1,u_2$ different from $u_{\mathcal H}$, let $t_1,t_2$
be their $U/V$ coordinates. Then
\[
 u_2\in\mathcal Hu_1
 \iff t_2-t_1\in\mathbb F_p^*\sigma .
\]
At most one of the $(q-1)/(p-1)$ equally likely lines $\mathbb F_p\sigma$
contains $t_2-t_1$. If either point is fixed, the event is impossible.
Thus $\Pr[u_2\in\mathcal Hu_1]\le(p-1)/(q-1)$. Also
$\Pr[\mathcal Hu_1=\{u_1\}]=\Pr[u_{\mathcal H}=u_1]\le1/(q+1)$.
A union bound over the points of $\mathcal U$ and the ordered pairs
of distinct points in $\mathcal U$ gives
\[
 \Pr[\mathcal H\text{ is excluded}]
 \le\frac{|\mathcal U|}{q+1}
 +|\mathcal U|(|\mathcal U|-1)\frac{p-1}{q-1},
 \qquad |\mathcal U|\le r .
\]

\emph{Part \textup{(iii)}.}
For nonexcluded $\mathcal H$, Lemma~\ref{lem:quotient-data} gives
$\deg\mathcal D_{\mathcal H}=r$ and Frobenius invariance. Each orbit
meets $\mathcal U$ at most once, so
\[
 \mathsf P_{\mathcal H}^*\mathcal D_{\mathcal H}
 =\sum_{u\in\mathcal U}\mathcal L(u)\sum_{\mathbf G\in\mathcal H}[\mathbf Gu]
 =\sum_{\mathbf G\in\mathcal H}\mathbf G\mathcal L,\qquad
 \deg\mathcal N_{\mathcal H}=pr-r .
\]

\emph{Part \textup{(iv)}.}
Fix one geometric point $u_2$ in the Frobenius orbit of $v$.
If $v\in\supp\mathcal N_{\mathcal H}$, then $u_2$ lies in the
$\mathcal H$-orbit of some $u_1\in\mathcal U$ distinct from $u_2$.
By~\eqref{eq:coverage},
\[
 \Pr[v\in\supp\mathcal N_{\mathcal H}]
 \le\sum_{u_1\in\mathcal U\setminus\{u_2\}}\Pr[u_2\in\mathcal Hu_1]
 \le\frac{r(p-1)}{q-1} .\qedhere
\]
\end{proof}

Appendix~\ref{sec:explicit} verifies the encoding and input-length
bounds for $\F_n$.

\Needspace{23\baselineskip}
\section{Explicitness and Input Lengths}\label{sec:explicit}

We give a polynomial-time algorithm for $\F_n$ and show why it
suffices to analyze communication at the lengths $n_p$.

\subsection{Evaluating the Function}\label{sec:evaluation}

\begin{proof}[Proof of Lemma~\ref{lem:explicit}]\hypertarget{proof:lem:explicit}{}
Given $\mathbf x,\mathbf y\in\{0,1\}^n$, enumerate the odd primes
$p\le n$ since $p\le d\le n_p$. For each, compute $d,q,|\mathcal I|$,
$m=|\mathcal I|q^{8d+6}$ and $n_p=4\lceil\log m\rceil$, using the bit
length of $m-1$ for $\lceil\log m\rceil$. All these integers have
polynomial bit length for fixed $a$. Take the largest $p$ with
$n_p\le n$, returning $0$ if none exists. With $1/2-\varepsilon=u/v$
as in Section~\ref{sec:list}, binary search for the largest integer
$b\in[0,n_p]$ with $b^v\le n_p^u$ gives $t$.

\emph{Constructing the field.}
Enumerate the $q$ monic degree-$2a$ polynomials in $\mathbb F_p[T]$
in the order of Section~\ref{sec:list}. Take the first $\varphi$ with
$\varphi\mid T^{p^{2a}}-T$ and $\gcd(\varphi,T^{p^{2a/r}}-T)=1$ for
every prime $r\mid 2a$. These tests characterize irreducibility: for
each positive integer $s$, $T^{p^s}-T$ is the product of the distinct
monic irreducibles of degrees dividing $s$. Compute the powers by repeated squaring modulo $\varphi$.

\emph{Evaluating the queries.}
Decode the first $n_p$ bits of each input as in Section~\ref{sec:encoding}.
Return $0$ if either encoding is illegal. Otherwise compute the $t$
vertices by affine operations modulo $m$ and apply $\dec$ to their first
coordinates. Enumerating the $q+1$ points and at most $q$ choices of
$\sigma$ per point decodes the subgroup indices. For each query, compute
$\det\mathbf B$ and $\mathbf e_{\mathbf G_{\mathcal H}}$
from~\eqref{eq:discrepancy} and apply Definition~\ref{def:test}.
Return the OR of the results.

The forms have degree at most $4d$, so each test uses $\operatorname{poly}(d)$
field operations of cost $\operatorname{poly}(\log q)$. Since $q=d^2$,
$d\le n_p\le n$ and $t\le n$, the total time is $\operatorname{poly}(n)$.
\end{proof}

For $n\ge n_3$, only the first $n_p$ bits of each input affect the
answer. The next proof shows that $n_p=(1-o(1))n$, so ignoring the
other bits preserves the asymptotic bounds.

\subsection{Communication at Arbitrary Input Lengths}\label{sec:lengths}

\begin{proof}[Proof of Lemma~\ref{lem:parameters}]\hypertarget{proof:lem:parameters}{}
Since $|\mathcal I|<q^2$, $\log m=(8d+O(1))\log q$. Substituting $d=p^a$ and $q=p^{2a}$ gives (1). It also gives $\log(100t)\le(a(1/2-\varepsilon)+o(1))\log p$, while $\log(p/2)=(1-o(1))\log p$, proving (2).

For (3), $t^2\le n_p^{1-2\varepsilon}=O(p^{a(1-2\varepsilon)}\log p)$. Since $a\varepsilon\ge1+4\varepsilon$, $p^2t^2=O(p^{a-8\varepsilon}\log p)=o(d)$. Also $td/q=t/d\le p^2t^2/d$.

For (4), $\ell\le2\log q$, so Alice's encoding has at most $(8d+4)\log q<\log m<n_p$ bits. Since $m\ge q^{8d+6}$, $\lceil\log m\rceil\ge9$ for every odd prime $p$. Thus $t\le n_p^{1/2}=2\lceil\log m\rceil^{1/2}$ implies $3t\le2\lceil\log m\rceil$, and Bob's encoding has fewer than $n_p=4\lceil\log m\rceil$ bits. For (5), $p\ge3$ and $a\ge5$ give $p^{a-1}\ge81$, which implies $q/p>2d$ and $8dp\le q+1$.

For (6), let $p$ be the largest odd prime with $n_p\le n$ and let $p^+$ be
the next prime. The prime number theorem gives $p^+/p\to1$, so part~(1)
yields
\[
 1\le n/n_p<n_{p^+}/n_p\longrightarrow 1.
\]
By Definition~\ref{def:F}, truncation reduces $\F_n$ to $\F_{n_p}$,
and zero padding gives the reverse reduction. Both operations are local,
so the costs agree in all three models at every fixed error.
\end{proof}

Appendix~\ref{sec:replacement} constructs the replacement distribution
used to estimate the probability of deleting an input in
Section~\ref{sec:prefix-tests}.

\Needspace{20\baselineskip}
\section{A Replacement Distribution for Prefix Tests}\label{sec:replacement}

We prove Theorem~\ref{thm:prefix-model} using the notation of
Section~\ref{sec:prefix-tests}. Recall that $\omega_0\le\ee^s\nu_0$ and that
$\nu_0$ is uniform on prefixes through degree $d_0$. Our goal is to
find a distribution $\omega_1$ satisfying
\[
 \omega_1\le\ee^s\upsilon_{\mathcal K},\qquad
 \bigl|\E_{\omega_1}\mathsf h-\E_{\omega_0}\mathsf h\bigr|\le\eta
 \quad(\mathsf h\in\mathcal T).
\]
If no such distribution exists, a threshold on a small sample of tests
distinguishes $\nu_0$ from $\upsilon_{\mathcal K}$. Both distributions
are uniform on prefixes of degree at most $d_0$. We exploit this agreement
by bounding the threshold indicator from above and below with sums of
functions that read such prefixes.
Sections~\ref{sec:prefix-combinations} and~\ref{sec:prefix-fourier}
derive these bounds from Fourier approximation of prefix DNFs.

\subsection{Reduction to Pointwise Approximation}\label{sec:replacement-proof}

For an integer $d\ge0$, let $\mathcal Q_d$ be the real span of functions that each read a prefix of degree at most $d$. The union of two prefixes has degree at most the sum of their degrees. Since $\nu_0$ is prefix-uniform through degree $d_0$, we have
\begin{equation}\label{eq:prefix-product}
 \mathsf y\in\mathcal Q_d,\ \mathsf y'\in\mathcal Q_{d'}\ \Longrightarrow\ \mathsf y\mathsf y'\in\mathcal Q_{d+d'},
 \qquad
 \E_{\nu_0}\mathsf y=\E_{\upsilon_{\mathcal K}}\mathsf y\quad(\mathsf y\in\mathcal Q_{d_0}).
\end{equation}

\Needspace{6\baselineskip}
Let $\mathcal E$ be an event given by a Boolean combination of $m'\ge1$ tests in $\mathcal T$.

\begin{lemma}\label{lem:prefix-sandwich}
For each $0<\delta'<1$, there are an integer $u\ge0$ and
$\mathsf h_-,\mathsf h_+\in\mathcal Q_u$ with $\mathsf h_-\le\mathbf 1_{\mathcal E}\le\mathsf h_+$ and $\E_{\upsilon_{\mathcal K}}(\mathsf h_+-\mathsf h_-)\le\delta'$, where, for an absolute constant $c$,
\[
 u\le m'k_0+cw\ln(2q)\bigl[1+\ln(m'l+1)+m'+\ln(1/\delta')\bigr].
\]
\end{lemma}

We prove Lemma~\ref{lem:prefix-sandwich} in Section~\hyperlink{proof:lem:prefix-sandwich}{\ref*{sec:prefix-combinations}}.

\begin{proof}[Proof of Theorem~\ref{thm:prefix-model}]\hypertarget{proof:thm:prefix-model}{}
Suppose there is no distribution $\omega_1$ with the stated density and
approximation bounds. We construct a threshold event whose probability
gap contradicts Lemma~\ref{lem:prefix-sandwich}.

\paragraph{Separation by a mixture of tests.}
The vector $(\E_{\omega_0}\mathsf h)_{\mathsf h\in\mathcal T}$ lies outside the compact convex set $\{(\E_{\zeta_1}\mathsf h)_{\mathsf h\in\mathcal T}:\zeta_1\le\ee^s\upsilon_{\mathcal K}\}+[-\eta,\eta]^{\mathcal T}$, where $\zeta_1$ ranges over distributions. Separating and normalizing the coefficients to $\sum_{\mathsf h}|\beta_{\mathsf h}|=1$ gives
\[
 \sum_{\mathsf h}\beta_{\mathsf h}\E_{\omega_0}\mathsf h>\sup_{\zeta_1\le\ee^s\upsilon_{\mathcal K}}\sum_{\mathsf h}\beta_{\mathsf h}\E_{\zeta_1}\mathsf h+\eta.
\]
For $\beta_{\mathsf h}<0$, replace $\beta_{\mathsf h}\mathsf h$ by $|\beta_{\mathsf h}|(1-\mathsf h)-|\beta_{\mathsf h}|$. The constants cancel, and closure under complements gives a convex combination $\mathsf h_\star$ of tests satisfying $\E_{\omega_0}\mathsf h_\star-\sup_{\zeta_1\le\ee^s\upsilon_{\mathcal K}}\E_{\zeta_1}\mathsf h_\star>\eta$.

\paragraph{Sampling tests.}
Draw $m'$ tests independently according to the weights of this combination and write their average as $\mathsf h_{m'}$. Hoeffding's inequality gives $\Pr(|\mathsf h_{m'}-\mathsf h_\star|>\eta/16)\le2\ee^{-m'\eta^2/128}$ at each $\mathbf k$. Choose the least $m'$ with $2(1+\ee^s)\ee^{-m'\eta^2/128}\le\eta/16$, so $m'=O_\eta(s+1)$. Averaging over the draw fixes tests for which $\{|\mathsf h_{m'}-\mathsf h_\star|>\eta/16\}$ has mass at most $\eta/16$ under $\omega_0+\ee^s\upsilon_{\mathcal K}$. For $\zeta_1=\omega_0$ or any distribution $\zeta_1\le\ee^s\upsilon_{\mathcal K}$,
\[
 |\E_{\zeta_1}\mathsf h_{m'}-\E_{\zeta_1}\mathsf h_\star|\le\eta/16+\zeta_1(|\mathsf h_{m'}-\mathsf h_\star|>\eta/16)\le\eta/8.
\]
Hence $\E_{\omega_0}\mathsf h_{m'}-\sup_{\zeta_1\le\ee^s\upsilon_{\mathcal K}}\E_{\zeta_1}\mathsf h_{m'}>3\eta/4$.

\paragraph{A threshold that distinguishes the two distributions.}
Choose $\theta_0$ in the range of $\mathsf h_{m'}$ so that $\upsilon_{\mathcal K}(\mathsf h_{m'}>\theta_0)\le\ee^{-s}\le\upsilon_{\mathcal K}(\mathsf h_{m'}\ge\theta_0)$. Relative to $\upsilon_{\mathcal K}$, give $\zeta_0$ density $\ee^s$ above $\theta_0$ and zero below it. Spread the remaining probability uniformly over $\{\mathsf h_{m'}=\theta_0\}$. Then $\zeta_0\le\ee^s\upsilon_{\mathcal K}$. For any distribution $\zeta_1\le\ee^s\upsilon_{\mathcal K}$, $(\mathsf h_{m'}-\theta_0)(\zeta_0-\zeta_1)\ge0$ pointwise, so $\E_{\zeta_0}\mathsf h_{m'}\ge\E_{\zeta_1}\mathsf h_{m'}$. Since
\[
 \int_0^1\bigl(\omega_0(\mathsf h_{m'}\ge\theta)-\zeta_0(\mathsf h_{m'}\ge\theta)\bigr)\,d\theta=\E_{\omega_0}\mathsf h_{m'}-\E_{\zeta_0}\mathsf h_{m'}>3\eta/4,
\]
some $\theta\in[0,1]$ gives an event
$\mathcal E=\{\mathbf k\in\mathcal K:\mathsf h_{m'}(\mathbf k)\ge\theta\}$ with $\omega_0(\mathcal E)-\zeta_0(\mathcal E)>\eta/2$. This requires $\theta>\theta_0$, since otherwise $\zeta_0(\mathcal E)=1$. Therefore $\ee^{-s}\zeta_0(\mathcal E)=\upsilon_{\mathcal K}(\mathcal E)$ and
\[
 \nu_0(\mathcal E)\ge\ee^{-s}\omega_0(\mathcal E)>\upsilon_{\mathcal K}(\mathcal E)+\ee^{-s}\eta/2.
\]

\paragraph{Upper bound on the distinguishing advantage.}
The event $\mathcal E$ is a Boolean combination of the $m'$ sampled tests. Apply Lemma~\ref{lem:prefix-sandwich} with $\delta'=\ee^{-s}\eta/4$. Since $m'=O_\eta(s+1)$, $\ln(m'l+1)\le\ln(m'+1)+\ln(l+1)$, and $\ln(1/\delta')=s+\ln(4/\eta)$, the budget~\eqref{eq:prefix-model-budget} puts the resulting $\mathsf h_\pm$ in $\mathcal Q_{d_0}$. By~\eqref{eq:prefix-product},
\[
 \nu_0(\mathcal E)-\upsilon_{\mathcal K}(\mathcal E)\le\E_{\nu_0}\mathsf h_+-\E_{\upsilon_{\mathcal K}}\mathsf h_-=\E_{\upsilon_{\mathcal K}}(\mathsf h_+-\mathsf h_-)\le\ee^{-s}\eta/4,
\]
a contradiction. The resulting $\omega_1$ satisfies $\KL(\omega_1\Vert\upsilon_{\mathcal K})=\E_{\omega_1}\ln(\omega_1/\upsilon_{\mathcal K})\le s$.
\end{proof}

The threshold event is a Boolean combination of prefix tests.
To prove Lemma~\ref{lem:prefix-sandwich}, we first handle a single DNF.

\subsection{Pointwise Bounds for Boolean Combinations}\label{sec:prefix-combinations}

We group the satisfying inputs by the first term they satisfy. This
lets us turn a mean-square approximation into pointwise bounds.

\Needspace{6\baselineskip}
Let $\mathsf h$ be a prefix DNF of width at most $w$. On $\mathcal K$, write $\|\cdot\|_2$ for the $L^2(\upsilon_{\mathcal K})$ norm.

\begin{lemma}\label{lem:prefix-dnf-tail}
There is an absolute constant $c>0$ such that for every integer $d\ge0$,
\[
 \min_{\mathsf y\in\mathcal Q_d}\|\mathsf h-\mathsf y\|_2^2
 \le c\exp\!\left(-\frac{d}{cw\ln(2q)}\right).
\]
\end{lemma}

We prove Lemma~\ref{lem:prefix-dnf-tail} in
Section~\hyperlink{proof:lem:prefix-dnf-tail}{\ref*{sec:prefix-fourier}}.

\begin{proof}[Proof of Lemma~\ref{lem:prefix-sandwich}]\hypertarget{proof:lem:prefix-sandwich}{}
\emph{A DNF without a core.} Let $\mathsf h$ be a prefix DNF of width at
most $w$ with $l'\le l$ terms. For $i\in[l']$, let $\mathsf a_i$ be the
indicator of the $i$th term. Set $\mathsf h_{<i}=\bigvee_{i'<i}\mathsf a_{i'}$
and let $\mathsf h'_{<i}$ be its orthogonal projection onto $\mathcal Q_d$.
Since $\mathsf h_{<i}$ is itself a prefix DNF of width at most $w$,
Lemma~\ref{lem:prefix-dnf-tail} bounds $\|\mathsf h_{<i}-\mathsf h'_{<i}\|_2^2$ by $\tau_d=c\exp[-d/(cw\ln(2q))]$. Decompose $\mathsf h$ by its first satisfied term and replace $\mathsf h_{<i}$ by $\mathsf h'_{<i}$ to define $\mathsf h_0$ by
\[
 \mathsf h=\sum_i\mathsf a_i(1-\mathsf h_{<i}),\qquad \mathsf h_0=\sum_i\mathsf a_i(1-\mathsf h'_{<i}).
\]
Then $\mathsf h_0=0$ on $\{\mathsf h=0\}$ and $\|\mathsf h_0-\mathsf h\|_2\le l\sqrt{\tau_d}$. Define
\[
 \mathsf h_-=2\mathsf h_0-\mathsf h_0^2,\qquad \mathsf h_+=\mathsf h_-+\Bigl(\sum_i\mathsf a_i\Bigr)(1-\mathsf h_0)^2.
\]
Since $\sum_i\mathsf a_i\ge1$ on $\{\mathsf h=1\}$, these functions sandwich $\mathsf h$ pointwise. By~\eqref{eq:prefix-product},
\[
 \E_{\upsilon_{\mathcal K}}(\mathsf h_+-\mathsf h_-)\le l\|\mathsf h_0-\mathsf h\|_2^2\le l^3\tau_d,
 \quad \mathsf h_0\in\mathcal Q_{w+d},\quad \mathsf h_\pm\in\mathcal Q_{3w+2d}.
\]
Choose the least $d$ such that $l^3\tau_d\le\delta'$. Then $3w+2d=O(w\ln(2q)[1+\ln(l+1)+\ln(1/\delta')])$. Constant tests use equal constant bounds.

\emph{Boolean combinations.} Let $\mathsf h_1,\ldots,\mathsf h_{m'}$ be prefix DNFs of width at most
$w$ and at most $l$ terms each. Write $\mathbf 1_{\mathcal E}=\mathsf B(\mathsf h_1,\ldots,\mathsf h_{m'})$
for a Boolean function $\mathsf B:\{0,1\}^{m'}\to\{0,1\}$, and write
$\mathbf 1$ for the all-ones vector and $\mathbf 1_{\mathcal S_2}$ for
the indicator vector of $\mathcal S_2\subseteq[m']$. Expand $\mathsf B(\mathsf h_1,\ldots,\mathsf h_{m'})=\sum_{\mathcal S_1\subseteq[m']}\beta_{\mathcal S_1}\prod_{i\in\mathcal S_1}(1-\mathsf h_i)$, where
\[
 \beta_{\mathcal S_1}=\sum_{\mathcal S_2\subseteq\mathcal S_1}(-1)^{|\mathcal S_1|-|\mathcal S_2|}\mathsf B(\mathbf 1-\mathbf 1_{\mathcal S_2}),\qquad
 \sum_{\mathcal S_1}|\beta_{\mathcal S_1}|\le\sum_{\mathcal S_1}2^{|\mathcal S_1|}=3^{m'}.
\]
Each product is the complement of a DNF with at most $m'l$ terms and width at most $w$. Sandwich these products with error $\delta'3^{-m'}$, reversing the bounds for negative coefficients. The total gap is at most $\delta'$, and the required degree is $O(w\ln(2q)[1+\ln(m'l+1)+m'+\ln(1/\delta')])$.

\emph{Tests with cores.} Let $\mathbf j^*$ be the coordinatewise maximum of the cores, so $\deg\mathbf j^*\le m'k_0$. Given $\mathbf k_{\le\mathbf j^*}=\mathbf k^*$, a term inconsistent with the core value vanishes. Every other term keeps its assignments outside the core and has additional degree at most $w$. For each $\mathbf k^*$, if test $i$ is the complement of a DNF, use the DNF and negate the $i$th input of $\mathsf B$. For each possible core value $\mathbf k^*$, apply the preceding
construction to obtain $\mathsf h_{\pm,\mathbf k^*}$ on the remaining
layers. Combine them by
\[
 \mathsf h_\pm=\sum_{\mathbf k^*}\mathbf 1_{\{\mathbf k_{\le\mathbf j^*}=\mathbf k^*\}}\mathsf h_{\pm,\mathbf k^*}.
\]
Each term reads the combined core and a prefix outside it, giving the stated degree bound. Under $\upsilon_{\mathcal K}$ the remaining layers are independent and uniform given the core, so
\[
 \E_{\upsilon_{\mathcal K}}(\mathsf h_+-\mathsf h_-)
 =\sum_{\mathbf k^*}\upsilon_{\mathcal K}(\mathbf k_{\le\mathbf j^*}=\mathbf k^*)\,
   \E_{\upsilon_{\mathcal K}}\bigl[\mathsf h_{+,\mathbf k^*}-\mathsf h_{-,\mathbf k^*}\bigm|\mathbf k_{\le\mathbf j^*}=\mathbf k^*\bigr]\le\delta'.\qedhere
\]
\end{proof}

It remains to prove the mean-square estimate in
Lemma~\ref{lem:prefix-dnf-tail}, used above for the disjunction
$\mathsf h_{<i}$ of the terms preceding term $i$.

\subsection{Fourier Approximation of a Prefix DNF}\label{sec:prefix-fourier}

A frequency with a single nonzero coordinate can have high prefix
degree. We randomly mix each layer with earlier layers so that the
expected number of nonzero coordinates is at least the prefix degree.

\begin{proof}[Proof of Lemma~\ref{lem:prefix-dnf-tail}]\hypertarget{proof:lem:prefix-dnf-tail}{}
\emph{Encoding field coordinates.}
Assume $\mathsf h$ is nonconstant. For each scalar coordinate of $\mathbf k$, use a binary tree with the
$q$ field elements as leaves. At a node with $a\ge2$ leaves, split them
into groups of sizes $\lfloor a/2\rfloor,\lceil a/2\rceil$. Use an independent
bit to choose a child with probability proportional to its size. On a path
with subtree sizes $q=a_0,\ldots,a_r=1$,
\[
 \Pr[\text{path}]=\prod_{i=1}^r\frac{a_i}{a_{i-1}}=\frac1q,\qquad
 r\le\lceil\log q\rceil,\qquad
 \frac13\le\frac{a_i}{a_{i-1}}\le\frac23 .
\]
Index all internal nodes, and let $x_i$ be the bit assigned to node
$i$. The bit vector $\mathbf x$ has product law $D$ with
$p_i=\Pr[x_i=1]$. Reading the leaf selected in each tree gives
$\mathbf k(\mathbf x)$, which is uniform by the path probabilities above.
Each term of $\mathsf h$ fixes at most $2w$ coordinates, hence
$\mathsf H(\mathbf x)=\mathsf h(\mathbf k(\mathbf x))$ is a Boolean DNF
of width at most $w'=2w\lceil\log q\rceil$.

\emph{Fourier mass on the Boolean cube.}
In the sign convention of Servedio~\cite[Section~2]{serv}, the DNF
computes $2\mathsf H-1$. For sets $S$ of bit indices, the orthonormal
basis functions and the parameter $\beta$ of Servedio~\cite[Section~4]{serv}
are
\[
 \phi_S(\mathbf x)=\prod_{i\in S}\frac{x_i-p_i}{\sqrt{p_i(1-p_i)}},
 \qquad \beta=\max_i\frac1{\min\{p_i,1-p_i\}}\le3 .
\]
For $0<\varepsilon'<1$, set $b=48w'\log(4/\varepsilon')$.
Since $b\ge16\beta w'\log(4/\varepsilon')$ and
$\E_D\phi_S=0$ for $S\ne\varnothing$, Servedio~\cite[Section~4.1, Lemma~14]{serv} gives
\[
 \sum_{|S|>b}\E_D[\mathsf H\phi_S]^2
 =\tfrac14\sum_{|S|>b}\E_D[(2\mathsf H-1)\phi_S]^2
 \le\varepsilon'/8 .
\]
For an integer $u\ge0$, take $\varepsilon'=4\cdot2^{-u/(48w')}$ if this
is below one, and use $\operatorname{Var}_D(\mathsf H)\le1/4$ otherwise.
Then $\sum_{|S|>u}\E_D[\mathsf H\phi_S]^2\le 2^{-u/(48w')}$.

For each scalar coordinate $j$ of $\mathbf k$, let $I_j$ index
the bits of its tree and $\mathbf k(j)$ be the selected field element.
Independence across trees gives
\[
 \E_D[\phi_S\mid\mathbf k]
 =\prod_{j:I_j\cap S\ne\varnothing}
 \E_D[\phi_{I_j\cap S}\mid\mathbf k(j)] .
\]
Let $\mathsf S=\sum_{|S|\le u}\E_D[\mathsf H\phi_S]\phi_S$.
Each summand of $\E_D[\mathsf S\mid\mathbf k]$ therefore reads at most
$u$ field coordinates. Fix a nontrivial additive character $\chi$ of
$\Fq$. For $\bxi\in\mathcal K$, write
$\chi_{\bxi}(\mathbf k)=\chi(\bxi^\top\mathbf k)$ and
$\widehat{\mathsf h}(\bxi)=\E_{\upsilon_{\mathcal K}}[\mathsf h\overline{\chi_{\bxi}}]$.
If $|\bxi|_0$, the number of nonzero scalar coordinates, exceeds $u$,
each summand is independent of at least one coordinate on which
$\chi_{\bxi}$ is nonconstant. Averaging each summand over such a coordinate gives
$\E_D[\mathsf S\overline{\chi_{\bxi}(\mathbf k)}]=0$.
Parseval and conditional Jensen yield
\begin{equation}\label{eq:scalar-tail}
 \sum_{|\bxi|_0>u}|\widehat{\mathsf h}(\bxi)|^2
 \le\|\mathsf h-\E_D[\mathsf S\mid\mathbf k]\|_2^2
 \le\E_D[(\mathsf H-\mathsf S)^2]
 \le 2^{-u/(48w')}.
\end{equation}

\emph{From coordinates to prefixes.}
Write $\bxi$ in the same layers as $\mathbf k$. Set
$j_v(\bxi)=\max(\{i:\bxi_{v,i}\ne\mathbf0\}\cup\{0\})$ and
$j(\bxi)=\sum_v e_vj_v(\bxi)$. At each $v$, independently draw a block
lower triangular matrix $\mathbf L_v$ with $n_v\times n_v$ blocks
in $\Fq^{2e_v\times2e_v}$. Draw the blocks strictly below the diagonal
uniformly and the diagonal blocks uniformly among invertible matrices,
all independently. Put $\mathbf L=\bigoplus_v\mathbf L_v$.
For any prefix $\mathbf j$, the corresponding leading submatrices give an invertible
$\mathbf L_{\le\mathbf j}$. For any value $\mathbf a$ of the prefix,
\[
 (\mathbf L\mathbf k)_{\le\mathbf j}=\mathbf a
 \iff \mathbf k_{\le\mathbf j}=\mathbf L_{\le\mathbf j}^{-1}\mathbf a,
 \qquad
 \widehat{\mathsf h\circ\mathbf L}(\mathbf L^\top\bxi)=\widehat{\mathsf h}(\bxi).
\]
Thus $\mathsf h\circ\mathbf L$ is a prefix DNF of width at most $w$.
The Fourier identity follows by the substitution $\mathbf k'=\mathbf L\mathbf k$.

Fix $v$ with $r=j_v(\bxi)>0$ and put $\mathbf y=\mathbf L^\top\bxi$.
For $i\le r$,
\[
 \mathbf y_{v,i}=\sum_{a=i}^r(\mathbf L_v)_{a,i}^\top\bxi_{v,a}
 \ \sim\
 \begin{cases}
 \upsilon_{\Fq^{2e_v}}, & i<r,\\
 \upsilon_{\Fq^{2e_v}\setminus\{\mathbf0\}}, & i=r .
 \end{cases}
\]
Indeed, the $a=r$ summand is uniform on the indicated set and independent
of the others. Each of these $2e_vr$ coordinates is nonzero with
probability at least $1-1/q$. All later layers vanish. With
$j=j(\bxi)$ and $x=|\mathbf y|_0$, we obtain
\[
 0\le x\le2j,\qquad
 j\le2j(1-1/q)\le\E x\le\tfrac j2+\tfrac{3j}2\Pr[x\ge j/2].
\]
For $u=\lfloor d/2\rfloor$ and $j>d$, this gives $\Pr[x>u]\ge1/3$.
Apply~\eqref{eq:scalar-tail} to $\mathsf h\circ\mathbf L$ and average to get
\[
 \tfrac13\sum_{j(\bxi)>d}|\widehat{\mathsf h}(\bxi)|^2
 \le \E_{\mathbf L}\sum_{|\mathbf L^\top\bxi|_0>u}
 |\widehat{\mathsf h\circ\mathbf L}(\mathbf L^\top\bxi)|^2
 \le 2^{-u/(48w')}.
\]
The characters with $j(\bxi)\le d$ are precisely those that depend on a
prefix of degree at most $d$. Their real and imaginary parts span
$\mathcal Q_d$, and the truncated sum is real by conjugate symmetry. Hence
\[
 \min_{\mathsf y\in\mathcal Q_d}\|\mathsf h-\mathsf y\|_2^2
 =\sum_{j(\bxi)>d}|\widehat{\mathsf h}(\bxi)|^2
 \le 3\cdot2^{-\lfloor d/2\rfloor/(48w')}
 \le c\exp[-d/(cw\ln(2q))].\qedhere
\]
\end{proof}

This supplies the mean-square estimate used in
Section~\ref{sec:prefix-combinations}. The resulting pointwise bounds
rule out the distinguishing threshold in Section~\ref{sec:replacement-proof}
and complete the proof of Theorem~\ref{thm:prefix-model}.

\Needspace{16\baselineskip}
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{plain}
\bibliography{11_references}
\end{document}